\pdftrailerid{}
\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[hidelinks,pdfcreator={},pdfproducer={}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\fraksl}{\mathfrak{sl}}
\newcommand{\frakgl}{\mathfrak{gl}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Flat}{\operatorname{Flat}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\MWC}{\operatorname{MWC}}
\newcommand{\GT}{\operatorname{GT}}
\newcommand{\EPR}{\operatorname{EPR}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}

\title{\textbf{Triangle Rigidity, Formal Commuting-Slice Normal Forms, and Non-Reducedness in Holographic Tensor Fibers}}
\author{Whetstone Math Research Group}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Given a finite simple graph $G = (T, E)$ with bond dimensions $d_e \ge 2$ over a field $k$ ($p \nmid d_e$), let $\calV_G \subset \mathcal{H}_G$ be the simultaneous Ryu--Takayanagi (RT) flattening-rank determinantal scheme cut out by all $(r_B+1)$-minors across all bipartitions $B \subseteq T$ ($r_B = \prod_{e \in \delta_G(B)} d_e$), around the EPR graph tensor $P_G$. We prove an all-orders scheme-theoretic formal local normal form $\widehat{\calO}_{\calV_G, P_G} \cong k[[U]] \mathbin{\widehat{\otimes}_k} \widehat{\calO}_{\calC_G, 0}$ (which descends to an \'etale-local normal form via faithful flatness; Theorem~\ref{thm:normal-form}), where $\calC_G$ is cut out solely by the homogeneous quadratic ideal $J_{\mathrm{comm}}$ of cross-triangle shared-edge commutators in $\fraksl_{d_e}$, with Zariski tangent space $T_{P_G}\calV_G = T_{P_G}\calO_G \oplus \bigoplus_{\tau\in\triangle(G)} \bigotimes_{e\in\tau}\fraksl_{d_e}$ (Theorem~\ref{thm:infinitesimal}).

This normal form yields a complete three-tier local classification at $P_G$ under $p \nmid d_e$: (i)~\emph{orbit rigidity} ($T_{P_G}\calV_G = T_{P_G}\calO_G$, equivalently $\calV_G = \overline{\calO_G}$ scheme-theoretically near $P_G$) holds if and only if $G$ is triangle-free (Corollary~\ref{cor:tf-scheme}); (ii)~\emph{smoothness} of $\calV_G$ at $P_G$ holds if and only if no edge of $G$ lies in two distinct triangles (Corollary~\ref{cor:smooth}); and (iii)~\emph{reducedness} of $\calO_{\calV_G, P_G}$ (equivalently of $\widehat{\calO}_{\calV_G, P_G}$) holds if and only if every edge of $G$ lying in two or more triangles has bond dimension $d_e = 2$ (Corollary~\ref{cor:non-reduced} and Theorem~\ref{thm:k4}(a)). Non-reducedness for every shared edge with $d_e \ge 3$ is proved directly via a characteristic-independent $14$-monomial nilpotent witness at $d = 3$ and formal spectral-idempotent block separation for $d > 3$; on $K_4$ with qubit bonds, $\calC_{K_4}(2)$ is reduced with exactly $11$ geometrically irreducible components (Theorem~\ref{thm:k4}(b)). At the combinatorial level, triangle-freeness likewise characterizes capacity-locked quotient rigidity and universal $0$-extension energy rigidity on the cut-equivalent bulk-graph fiber $\mathcal{G}(s_G)$ (Theorem~\ref{thm:metric-rigidity}), forcing local linear equivalence with $\GT_G(q)$ on singleton-saturating tensor networks (Corollary~\ref{cor:spectral-sat}). Finally, we establish exact fixed-subspace cross-commuting extrema $F_3(d) = d^2 - 1$ and $F_m(d) = m\lfloor d^2/4\rfloor$ ($m \ge 4$) in $\fraksl_d$, and compare explicit commuting families on book graphs $B_m$ to obtain an onset upper bound $m \le 4$ for $d \ge 3$ while leaving the $m = 3$ moving-subspace question open (Theorem~\ref{thm:book}). Exact-$\Q$ finite checks and auxiliary Lean~4 proofs accompany the manuscript.
\end{abstract}

\tableofcontents

\section{Introduction and Summary of Results}

\subsection{Three Fibers Over a Boundary Cut Function}
In discrete holography and random tensor networks~\cite{RT06,BNOSSW15,HNQTWY16,NW20,AR20,AHC23}, every finite weighted undirected bulk graph $H = (V(H), E(H), w)$ with boundary terminal set $T \subseteq V(H)$ defines a min-cut entropy vector $S_H : 2^T \to \R_{\ge 0}$ via the Ryu--Takayanagi (RT) formula
\begin{equation}\label{eq:rt-cut}
S_H(B) \;:=\; \min_{\substack{U \subseteq V(H)\\ U \cap T = B}} w(\delta_H(U)), \qquad B \subseteq T.
\end{equation}
For any tensor network $T_H \in \bigotimes_{i \in T} V_i$ supported on $H$ with bond dimension $q^{w_e}$ on edge $e$ ($q \in \Z_{\ge 2}$), every bipartition flattening satisfies the algebraic RT rank upper bound
\begin{equation}\label{eq:rt-rank}
\rank\Flat_B(T_H) \;\le\; q^{S_H(B)} \qquad (\forall B \subseteq T).
\end{equation}
For positive integer weights $w_e \in \Z_{\ge 1}$ and physical spaces satisfying $\dim V_i \ge q^{S_H(\{i\})}$, trimming each physical leg $V_i$ to a $q^{S_H(\{i\})}$-dimensional subspace $V_i' \subseteq V_i$ (via inclusion $V_i' \hookrightarrow V_i$, which preserves flattening ranks) reduces to the critical-dimension case where~\eqref{eq:rt-rank} is saturated on each bipartition over $\C$ for generic local tensors by the quantum max-flow/min-cut theorem of Cui--Freedman--Sattath--Stong--Minton~\cite[Thm.~3.8]{CFSSM16} (hence simultaneously across all $2^{|T|}$ bipartitions on a nonempty Zariski-open locus). That theorem treats the open physical legs, of capacity $S_H(\{i\})$ at the critical dimensions, as cuttable edges of the extended network, whereas $S_H(B)$ fixes terminal memberships; the two min-cut values agree. Indeed, an extended-network cut whose terminal side is $C \subseteq T$ while its physical-leg side is $B$ costs at least $S_H(C) + \sum_{i \in B \triangle C} S_H(\{i\}) \ge S_H(B)$, by repeated use of subadditivity $S_H(X \cup \{i\}) \le S_H(X) + S_H(\{i\})$ (submodularity with $S_H(\emptyset) = 0$) and complementation symmetry $S_H(X) = S_H(T \setminus X)$, which give $S_H(X \setminus \{i\}) \le S_H(X) + S_H(\{i\})$; the reverse inequality is immediate by taking $C = B$. By contrast, in random tensor-network ensembles (independent Haar-random or complex-Gaussian local tensors, as opposed to arbitrary deterministic assignments) in the large-bond limit $q \to \infty$ with unique minimal cuts and integer R\'enyi index $\alpha \ge 2$~\cite{HNQTWY16}, the normalized R\'enyi entropies satisfy $S_\alpha(B)/\log q \to S_H(B)$ in probability.

Most work on the holographic entropy cone $\mathrm{HEC}_N$~\cite{BNOSSW15,CHHHSW19,HHR22,AHC23,HR25,HR25b} studies the \emph{image} of the RT map $H \mapsto S_H$ (its linear facets, extreme rays, and tree/graph realizability). Here we study the complementary inverse problem over the cut vector $s_G$ of a fixed simple boundary graph $G = (T, E, c)$ ($T \neq \emptyset$, $c_e > 0$). To avoid any conflation between combinatorial graphs, tensor-network contractions, and ambient determinantal equations, we distinguish three mathematically separate objects throughout the paper:
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item \emph{The cut-equivalent bulk-graph fiber} $\mathcal{G}(s_G)$: all finite undirected capacitated graphs $H = (V(H), E(H), w)$ with $T \subseteq V(H)$ and $S_H(B) = s_G(B)$ for all $B \subseteq T$ (defined for arbitrary positive real capacities $c_e > 0$).
\item \emph{The tensor-network realization fiber} $\mathcal{N}(s_G, q)$: all tensor networks $T_H \in \bigotimes_{i \in T} V_i$ contracted on graphs $H \in \mathcal{G}(s_G)$ with positive integer weights $w_e \in \Z_{\ge 1}$ and bond dimensions $q^{w_e}$.
\item \emph{The simultaneous RT-rank determinantal scheme} $\calV_G \subset \mathcal{H}_G = \bigotimes_{v \in T} V_v$: for positive integer bond dimensions $d_e \ge 2$ and critical physical spaces $V_v := \bigotimes_{e \ni v} k^{d_e}$ ($\dim V_v = \prod_{e \ni v} d_e$), the scheme cut out by all $(r_B + 1)$-minors of $\Flat_B(T)$ across all bipartitions $B \subseteq T$, where $r_B := \prod_{e \in \delta_G(B)} d_e$.
\end{enumerate}

The inclusions and distinctions among these three objects require precise hypotheses. When $G$ has \emph{integer} capacities $c_e \in \Z_{\ge 1}$ (note that an integer-weight bulk star can realize a boundary triangle with half-integral capacities $c_e = 1/2$, for which $q^{c_e}$ need not be integral) and the physical spaces are the critical spaces $V_i = k^{q^{s_G(\{i\})}}$, setting $d_e := q^{c_e} \in \Z_{\ge 2}$ embeds every $T_H \in \mathcal{N}(s_G, q)$ into $\calV_G$, with the maximally entangled EPR graph tensor $P_G = \bigotimes_{e \in E} I_e$ lying in both. However, $\calV_G$ is strictly larger than the Zariski closure of the graph tensor-network variety $\mathrm{TN}_G$ in general~\cite{LQY11,YL18,GLW18,BDLG21,BG26}: on a single triangle $G = K_3$, every nontrivial bipartition isolates a single vertex, so every flattening constraint $\rank\Flat_B(T) \le r_B$ is vacuous and $\calV_{K_3} = \mathcal{H}_{K_3}$. Likewise, the rank condition~\eqref{eq:rt-rank} concerns algebraic Schmidt ranks rather than von Neumann entropies of general quantum states; physically, the extra tangent directions $\bigotimes_{e \in \tau} \fraksl_{d_e}$ in Theorem~\ref{thm:infinitesimal} correspond to replacing a triangle of bipartite Bell pairs by an arbitrary tripartite state (cf.~\cite{AR20,NW20}), and $\calC_G$ is the compatibility condition when two such tripartite deformations share a bond.

Despite these differences, simultaneous flattening-rank determinantal schemes $\calV_G$ are natural objects in multilinear algebra and algebraic geometry independently of any network parameterization: they ask how tightly the algebraic rank inequalities of all bipartitions cut out the local-$\GL$ orbit of $P_G$. A single combinatorial threshold---the presence of \emph{triangles} in $G$, governed by the $2$-uniform intersecting-family dichotomy (star versus triangle)---controls both the combinatorial bulk-graph fiber $\mathcal{G}(s_G)$ and the first-order (tangent-space) geometry of $\calV_G$ at $P_G$, while smoothness and reducedness are governed by how triangles overlap. When $G$ is triangle-free, $\mathcal{G}(s_G)$ is rigidly collapsible onto $G$, every singleton-saturating $T_H \in \mathcal{N}(s_G, q)$ is locally linearly equivalent to $\GT_G(q)$, and the flattening minors define the orbit closure $\overline{\calO_G}$ scheme-theoretically near $P_G$, where this neighborhood is smooth. When $G$ contains at least one triangle and all triangles of $G$ are pairwise edge-disjoint (e.g.\ $G = K_3$), $\calV_G$ is still smooth at $P_G$ but strictly larger than the orbit. When $G$ contains overlapping triangles sharing an edge, $\calV_G$ is singular at $P_G$, and cross-triangle quadratic commutators in $\fraksl_{d_e}$ determine the entire completed (and \'etale-local) ring of $\calV_G$ at $P_G$---yielding a complete reducedness characterization: $\calO_{\calV_G, P_G}$ is reduced if and only if every edge shared by two or more triangles has bond dimension $d_e = 2$, and is scheme-theoretically \emph{non-reduced} at $P_G$ as soon as any shared edge has $d_e \ge 3$.

\subsection{Overview of Main Results and Prior-Art Positioning}

Figure~\ref{fig:trichotomy} illustrates the resulting structural trichotomy.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_rigidity_trichotomy.pdf}
\caption{The triangle-free rigidity trichotomy. (a)~On triangle-free graphs ($C_4, C_5, K_{2,3},\dots$), every cut-equivalent bulk graph $H$ admits a capacity-locked quotient $\pi : V(H) \to T$, forcing both metric energy rigidity $\calE_H^X = \calE_G^X$ (Theorem~\ref{thm:metric-rigidity}) and local $\GL_{\mathrm{loc}}$-rigidity $T_{P_G}\calV_G = T_{P_G}\calO_G$ (Theorem~\ref{thm:infinitesimal}). (b)~Any triangle permits a cut-preserving $\Delta \to Y$ move creating a strict Euclidean gap $E_Y - E_\Delta = 2\sqrt{3} - 3 > 0$. (c)~Two triangles sharing an edge ($K_4 - e$) generate an all-orders quadratic commutator obstruction $[A_{\tau_1,\mu}, A_{\tau_2,\nu}]_{e_{01}} = 0$ (Theorem~\ref{thm:normal-form}); for qubit bonds ($d_e = 2$), the completed or \'etale-local germ of $\calV_G$ at $P_G$ splits into $3$ irreducible formal branches of dimensions $169, 169, 162$ (Theorem~\ref{thm:book}(b)); this is a statement about the completed or \'etale-local germ, not by itself a count of distinct Zariski components through $P_G$.}
\label{fig:trichotomy}
\end{figure}

\begin{enumerate}\renewcommand{\labelenumi}{\textbf{Theorem~\Alph{enumi}.}}
\item \textbf{(Triangle-Free Bulk Contraction Rigidity; Theorem~\ref{thm:metric-rigidity} \& Corollary~\ref{cor:spectral-sat}).}
For any finite simple undirected graph $G = (T, E, c)$ ($T \neq \emptyset, c_e > 0$), $G$ is triangle-free if and only if every cut-equivalent bulk graph $H \in \mathcal{G}(s_G)$ admits a terminal-preserving capacity-locked quotient map $\pi : V(H) \to T$ (a graph-minor contraction with connected fibers whenever every component of $H$ meets $T$). Fiberwise for each individual $H \in \mathcal{G}(s_G)$, existence of a locked quotient is immediately equivalent to universal pseudometric $0$-extension energy rigidity $\calE_H^X(x) = \sum_{\{i,j\}\in E} c_{ij} d_X(x_i, x_j)$ and to attaining the isolating-cut multiway-cut bound $\MWC(H, T) = \frac{1}{2}\sum_{i\in T} S_H(\{i\})$~\cite{DJPSY94}, while Euclidean rigidity in $\R^2$ over the entire fiber $\mathcal{G}(s_G)$ likewise characterizes triangle-freeness of $G$.
In the vertex-sparsifier and mimicking-network literature~\cite{HKNR98,LM10,KR13,GHP17,KM23}, this characterizes when $G$ is automatically an exact contraction-realized flow and $0$-extension sparsifier of every graph sharing its terminal cuts. For integer capacities and any field $k$, blocking along $\pi$ yields $T_H \preceq \GT_G(q)$ and, when singleton flattening ranks saturate (with $\dim V_i \ge q^{s_G(\{i\})}$), mutual local linear equivalence $T_H \equiv \GT_G(q)$ on concise support spaces, all-cut RT saturation, and immediate equality at every Strassen spectral point~\cite{Str88,CVZ23}.

\item \textbf{(Infinitesimal RT-Rank Rigidity; Theorem~\ref{thm:infinitesimal}).}
Over any field $k$ with $\mathrm{char}\,k = 0$ or $p \nmid d_e$, for any nonempty finite simple graph $G = (T, E)$ with $d_e \ge 2$,
\begin{align*}
T_{P_G}\calV_G &\;=\; T_{P_G}\calO_G \;\oplus\; \bigoplus_{\tau \in \triangle(G)} \bigotimes_{e \in \tau} \fraksl_{d_e},\\
\dim_k T_{P_G}\calV_G - \dim_k T_{P_G}\calO_G &\;=\; \sum_{\tau \in \triangle(G)} \prod_{e \in \tau}(d_e^2 - 1).
\end{align*}
While the gauge isotropy algebra of a graph tensor is classical~\cite[Cor.~3.7]{BDLG21} (and first-order tangent spaces of weighted-graph-state parameterizations were studied by Cheng~\cite{Che26}), identifying the triangle sectors as the exact excess of the ambient simultaneous flattening-rank scheme $\calV_G$ characterizes local $\GL_{\mathrm{loc}}$-rigidity at $P_G$ by triangle-freeness of $G$.

\item \textbf{(Formal Local Normal Form, Smoothness, and Non-Reducedness; Theorem~\ref{thm:normal-form}, Corollaries~\ref{cor:tf-scheme} and~\ref{cor:non-reduced}).}
For every nonempty finite simple graph $G$ and field $k$ ($p \nmid d_e$), the completed local ring of $\calV_G$ at $P_G$ splits scheme-theoretically as
\[
\widehat{\calO}_{\calV_G, P_G} \;\cong\; k[[U]] \;\mathbin{\widehat{\otimes}_k}\; \widehat{\calO}_{\calC_G, 0} \qquad (\dim U = \dim \calO_G),
\]
where $\calC_G = \Spec k[W_\triangle]/J_{\mathrm{comm}}$ is cut out by the homogeneous quadratic ideal of cross-triangle shared-edge commutators $[A_{\tau,e;\mu}, A_{\sigma,e;\nu}] = 0$ ($\tau \neq \sigma$, $e \in \tau \cap \sigma$), with no additional higher-degree defining equations transverse to $\calO_G$. This scheme-theoretic statement yields three local consequences:
\begin{itemize}
\item \emph{Smoothness classification (Corollary~\ref{cor:smooth}):} $\calV_G$ is smooth at $P_G$ if and only if no edge of $G$ lies in two distinct triangles; orbit rigidity (triangle-freeness, Theorem~B) is strictly stronger.
\item \emph{Triangle-free smoothness (Corollary~\ref{cor:tf-scheme}):} extending locally the tree-model ideal theory---where Draisma--Kuttler~\cite[Thm.~1.7]{DK09} established the foundational reduction of equivariant tree models to vertex flattening ideals and Ho\c{s}ten--Paul--Schmidt--Skurt~\cite{HPSS26} established the pure flattening-minor equations and primality for tree tensor networks---to all triangle-free graphs (including non-trees such as $C_4, C_5, K_{2,3}$), the flattening minors define the orbit closure $\overline{\calO_G}$ scheme-theoretically near $P_G$, and this neighborhood is smooth.
\item \emph{Exact reducedness classification (Corollary~\ref{cor:non-reduced}):} under Theorem~C's standing hypothesis $p \nmid d_e$, both $\widehat{\calO}_{\calV_G, P_G}$ and $\calO_{\calV_G, P_G}$ are reduced if and only if every edge of $G$ lying in two or more triangles has bond dimension $d_e = 2$; whenever any edge $e_0$ with $d_{e_0} \ge 3$ is shared by at least two triangles, a characteristic-independent $14$-monomial nilpotent witness at $d = 3$ and formal spectral-idempotent block separation for $d > 3$ force both $\widehat{\calO}_{\calV_G, P_G}$ and $\calO_{\calV_G, P_G}$ to be \emph{non-reduced}, so the simultaneous flattening-minor ideal $I_G$ is not radical near $P_G$.
\end{itemize}

\item \textbf{(Cross-Commuting Subspace Extremality and Book-Graph Family Comparison; Theorem~\ref{thm:book}).}
Extending Schur's bound~\cite{Sch05,Jac44} and de Seguins Pazzis's $m = 2$ commuting-subspace inequality~\cite{dSP09}, diagonal-torus degeneration (cf.~\cite{ORS22}) yields exact fixed-subspace extrema $F_3(d) = d^2 - 1$ and $F_m(d) = m\lfloor d^2/4\rfloor$ ($m \ge 4$) for cross-commuting subspaces of $\fraksl_d$ (without assuming individual subspaces are abelian). On the $m$-page book graph $B_m$ with shared bond $d$ and binary outer bonds ($9$ slices per page): at $d = 2$ ($m \ge 2$), $\calC_{B_m}(2)$ identifies with the complete multipartite generalized binomial edge scheme~\cite{Rau13,SZ23,CDNW25}, giving $\dim\calC_{B_m}(2) = \max(27, 9m+2)$ ($m = 2 \to 3$); for every $d \ge 3$, comparing the single-page component $9(d^2 - 1)$ against the classical Schur square-zero commuting family~\cite{Gur92,LNS21,JS21} of dimension $(9m+1)\lfloor d^2/4\rfloor$ yields an \emph{upper bound} $m \le 4$ on collective dominance onset (not an exact transition), while the global $m = 3$ moving-subspace question is isolated as Open Problem~\ref{prob:moving-m3}.

\item \textbf{(Shared-Qubit Radicality and $K_4$ 11-Component Stratification; Theorem~\ref{thm:k4}).}
Whenever every edge of $G$ shared by two or more triangles has bond dimension $d_e = 2$ ($\mathrm{char}\,k \neq 2$, with arbitrary bond dimensions $d_e \ge 2$ on all non-shared edges), a multigraded binomial-exchange argument proves that $J_{\mathrm{comm}} = \bigcap_{I \subseteq \triangle(G)} P_I$ is radical, so $\calC_G$, $\widehat{\calO}_{\calV_G, P_G}$, and $\calO_{\calV_G, P_G}$ are all reduced (supplying the positive half of Corollary~\ref{cor:non-reduced}). On $K_4$ with qubit bonds, dropping the redundant $3$-triangle primes yields the exact $11$ geometrically irreducible components of the scheme $\calC_{K_4}(2) \subset \AAsp^{108}_k$: $4$ single-triangle ($\dim 27$), $6$ two-triangle ($\dim 20$), and $1$ four-triangle collective component $Z_4$ ($\dim 16$), while the closures of all four $15$-dimensional three-triangle active loci equal the irreducible codimension-$1$ boundary Weil divisors $Z_4 \cap \{A_\tau = 0\}$.
\end{enumerate}

\section{Triangle-Free Bulk Contraction and Metric Rigidity (Theorem~A)}
\label{sec:metric-rigidity}

\subsection{Setup and Statement}
Throughout this section, all graphs are finite, undirected, and have strictly positive real edge weights. Let $G = (T, E, c)$ be a simple graph on a nonempty terminal set $T \neq \emptyset$ with edge capacities $c_e > 0$ ($e \in E$), and write $c_{ij} := c_{\{i,j\}}$ for $\{i,j\} \in E$ and $c_{ij} := 0$ for $\{i,j\} \notin E$. Its cut function is $s_G(B) := \sum_{i \in B,\, j \in T \setminus B} c_{ij}$.
A \emph{bulk-decorated graph} on $T$ is a finite undirected capacitated graph $H = (V(H), E(H), w)$ with $T \subseteq V(H)$ and $w_e > 0$ for all $e \in E(H)$; it belongs to the cut-equivalent fiber $\mathcal{G}(s_G)$ if $S_H(B) = s_G(B)$ for all $B \subseteq T$, where $S_H(B)$ is defined by~\eqref{eq:rt-cut}.

For any pseudometric space $(X, d_X)$ (a symmetric function $d_X : X \times X \to \R_{\ge 0}$ with $d_X(x,x) = 0$ and the triangle inequality) and boundary placement $x : T \to X$, the \emph{bulk-eliminated $1$-harmonic metric energy} of $H$ is
\[
\calE_H^X(x) \;:=\; \inf_{\substack{y : V(H) \to X\\ y|_T = x}} \sum_{e=\{u,v\} \in E(H)} w_e\, d_X(y_u, y_v).
\]
Specializing to $(T, d_{\mathrm{disc}})$ ($d_{\mathrm{disc}}(i,j) = \mathbf{1}_{i \neq j}$) with $x = \id_T$ recovers the minimum multiway-cut value $\MWC(H, T) := \calE_H^{(T, d_{\mathrm{disc}})}(\id_T)$ (cf.\ the holographic multi-entropy and multiway-cut connection in~\cite{HLN26,JZ26}).

Given a terminal-preserving map $\pi : V(H) \to T$ ($\pi|_T = \id_T$) with fibers $F_i := \pi^{-1}(i)$, define the inter-fiber capacities for distinct $i, j \in T$ by
\[
w_H(F_i, F_j) \;:=\; \sum_{\substack{e = \{u,v\} \in E(H)\\ \{\pi(u), \pi(v)\} = \{i, j\}}} w_e.
\]
We say $\pi$ is a \emph{capacity-locked quotient map} onto $G$ if $w_H(F_i, F_j) = c_{ij}$ for every unordered pair of distinct terminals $\{i, j\} \subseteq T$.

\begin{theorem}[Triangle-Free Bulk Contraction and Metric/Multiway-Cut Rigidity]\label{thm:metric-rigidity}
Let $G = (T, E, c)$ be a finite simple undirected graph with $T \neq \emptyset$ and $c_e > 0$ for all $e \in E$. The following conditions are equivalent (with $(i)\Leftrightarrow(ii)$ as the combinatorial core and $(ii)\Leftrightarrow(iii)\Leftrightarrow(v)$ holding fiberwise for each individual $H \in \mathcal{G}(s_G)$):
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item $G$ is triangle-free;
\item every finite undirected capacitated graph $H$ with $T \subseteq V(H)$ and $S_H = s_G$ admits a terminal-preserving capacity-locked quotient map $\pi : V(H) \to T$;
\item every such $H$ satisfies $\calE_H^X(x) = \sum_{\{i,j\}\in E} c_{ij}\, d_X(x_i, x_j)$ for every pseudometric space $(X, d_X)$ and every $x : T \to X$;
\item every such $H$ satisfies $\calE_H^{\R^2}(x) = \sum_{\{i,j\}\in E} c_{ij}\, \|x_i - x_j\|_2$ for every $x : T \to \R^2$;
\item every such $H$ attains the isolating-cut bound~\cite{DJPSY94}
$\MWC(H, T) = \frac{1}{2}\sum_{i \in T} S_H(\{i\}) = \sum_{\{i,j\}\in E} c_{ij}$.
\end{enumerate}
Moreover, whenever every connected component of $H$ intersects $T$, every capacity-locked quotient map $\pi$ in~(ii) automatically has connected fibers $F_i$, hence is a genuine graph-minor vertex contraction.
\end{theorem}

\subsection{Self-Contained Proof of Theorem~\ref{thm:metric-rigidity}}

We begin with a self-contained real-weight proof of the fractional Lov\'asz--Cherkassky multiflow theorem~\cite{Lov76,Che77,Sch03} (cf.\ the discrete max-multiflow and network-decomposition framework of Cui et al.~\cite[Thms.~3--4, \S6.3]{CHHHSW19}).

\begin{lemma}[Real-Weight Fractional Lov\'asz--Cherkassky Multiflow]\label{lem:lc}
Let $H = (V, E_H, w)$ be a finite undirected graph with positive real capacities $w_e > 0$ and terminal set $T \subseteq V$. Let $\mathcal{P}$ be the finite set of simple paths in $H$ joining distinct terminals and containing no internal terminals. Then the maximum total value of a fractional multiflow $\lambda : \mathcal{P} \to \R_{\ge 0}$ obeying $\sum_{P \ni e} \lambda_P \le w_e$ for all $e \in E_H$ equals $\frac{1}{2}\sum_{i \in T} S_H(\{i\})$.
\end{lemma}
\begin{proof}
Working componentwise (or allowing extended pseudometrics $d_\ell : V \times V \to [0, \infty]$ between distinct connected components), fix for each terminal $i \in T$ a minimum isolating cut $U_i \subseteq V$ with $U_i \cap T = \{i\}$ and $w(\delta_H(U_i)) = S_H(\{i\})$. Every path $P \in \mathcal{P}$ connects two distinct terminals and crosses $\delta_H(U_i)$ at least once for each of its two endpoints $i$, giving the upper bound $\sum_{P \in \mathcal{P}} \lambda_P \le \frac{1}{2}\sum_{i \in T} S_H(\{i\})$.
For the lower bound, the dual of the finite linear program $\max\{\sum_P \lambda_P : \sum_{P \ni e}\lambda_P \le w_e,\, \lambda \ge 0\}$ minimizes $\sum_{e \in E_H} w_e \ell_e$ over $\ell : E_H \to \R_{\ge 0}$ such that every $P \in \mathcal{P}$ has $\ell$-length $\ge 1$. For any dual-feasible $\ell$, the shortest-path extended pseudometric $d_\ell : V \times V \to [0, \infty]$ satisfies $d_\ell(i, j) \ge 1$ for all distinct $i, j \in T$. Define $p_i(v) := \max\{0,\, \frac{1}{2} - d_\ell(i, v)\}$ for $i \in T, v \in V$ (with $p_i(v) = 0$ if $d_\ell(i,v) = \infty$). By the triangle inequality, at every $v \in V$ at most one $p_i(v)$ is positive. For each edge $e = \{u,v\}$, $\sum_{i \in T} |p_i(u) - p_i(v)| \le \ell_e$: if the same $i$ is positive at both $u$ and $v$ (or only one endpoint is positive), this follows from $|d_\ell(i,u) - d_\ell(i,v)| \le \ell_e$; if $p_i(u) > 0$ and $p_j(v) > 0$ for distinct $i, j$, then $p_i(u) + p_j(v) = 1 - d_\ell(i,u) - d_\ell(j,v) \le d_\ell(i,j) - d_\ell(i,u) - d_\ell(j,v) \le \ell_e$.
Setting $U_{i,t} := \{v \in V : p_i(v) > t\}$ for $t \in (0, \frac{1}{2})$, we have $U_{i,t} \cap T = \{i\}$ and by the coarea identity,
\[
\sum_{e \in E_H} w_e \ell_e
\;\ge\; \sum_{i \in T} \sum_{e=\{u,v\}} w_e |p_i(u) - p_i(v)|
\;=\; \sum_{i \in T} \int_0^{1/2} w(\delta_H(U_{i,t}))\, dt
\;\ge\; \frac{1}{2}\sum_{i \in T} S_H(\{i\}).
\]
Strong LP duality yields the equality.
\end{proof}

\begin{lemma}[Universal Pairwise Demand Locking and Metric Lower Bound]\label{lem:locking}
Let $G = (T, E, c)$ be any finite simple graph (not necessarily triangle-free) with $T \neq \emptyset, c_e > 0$, and let $H \in \mathcal{G}(s_G)$. Then every maximum fractional multiflow $\lambda : \mathcal{P} \to \R_{\ge 0}$ on $H$ satisfies:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item the total flow $f_{ij} := \sum_{P \in \mathcal{P}:\, \partial P = \{i,j\}} \lambda_P$ equals $c_{ij}$ for every pair of distinct terminals $i, j \in T$;
\item for every $B \subseteq T$ and every minimum cut $U \subseteq V(H)$ with $U \cap T = B$ and $w(\delta_H(U)) = S_H(B)$, every edge $e \in \delta_H(U)$ is saturated ($\sum_{P \ni e} \lambda_P = w_e$), and every path $P \in \mathcal{P}$ with $\lambda_P > 0$ crosses $\delta_H(U)$ exactly once if $|\partial P \cap B| = 1$ and zero times otherwise;
\item for every pseudometric space $(X, d_X)$ and $x : T \to X$,
$\calE_H^X(x) \ge \sum_{\{i,j\}\in E} c_{ij}\, d_X(x_i, x_j)$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lc}, $\sum_{\{i,j\}} f_{ij} = \frac{1}{2}\sum_{i \in T} S_H(\{i\}) = \frac{1}{2}\sum_{i \in T} s_G(\{i\}) = \sum_{\{i,j\}} c_{ij}$.
For each $i \in T$, $\sum_{j \neq i} f_{ij} \le S_H(\{i\}) = s_G(\{i\})$; summing over $i$ forces $\sum_{j \neq i} f_{ij} = s_G(\{i\})$ for all $i \in T$.
For any distinct $i, j \in T$, the flow crossing $\{i, j\} \mid (T \setminus \{i, j\})$ is bounded above by $S_H(\{i,j\})$:
\[
s_G(\{i\}) + s_G(\{j\}) - 2 f_{ij} \;=\; \sum_{u \in \{i,j\},\, v \notin \{i,j\}} f_{uv} \;\le\; S_H(\{i,j\}) \;=\; s_G(\{i\}) + s_G(\{j\}) - 2 c_{ij},
\]
so $f_{ij} \ge c_{ij}$ for all distinct $i, j \in T$ (note that for $\{i,j\} \notin E$, $f_{ij} \ge 0 = c_{ij}$ holds automatically). Since $\sum_{\{i,j\}} f_{ij} = \sum_{\{i,j\}} c_{ij}$, we obtain $f_{ij} = c_{ij}$ for all $i \neq j$, proving~(a).
For~(b), let $U$ be any min-cut with $U \cap T = B$, and let $n_U(P) := |P \cap \delta_H(U)|$. Every path separating $B$ from $B^c$ has $n_U(P) \ge 1$, while every other path has $n_U(P) \ge 0$. Hence
\begin{align*}
S_H(B) \;=\; w(\delta_H(U))
&\;\ge\; \sum_{e \in \delta_H(U)} \sum_{P \ni e} \lambda_P
\;=\; \sum_{P \in \mathcal{P}} \lambda_P\, n_U(P) \\
&\;\ge\; \sum_{i \in B,\, j \notin B} f_{ij}
\;=\; \sum_{i \in B,\, j \notin B} c_{ij}
\;=\; s_G(B) \;=\; S_H(B),
\end{align*}
forcing equality throughout and proving~(b).
For~(c), any $y : V(H) \to X$ with $y|_T = x$ satisfies
\begin{align*}
\sum_{e=\{u,v\} \in E(H)} w_e\, d_X(y_u, y_v)
&\;\ge\; \sum_{P \in \mathcal{P}} \lambda_P \sum_{e=\{u,v\} \in P} d_X(y_u, y_v) \\
&\;\ge\; \sum_{P \in \mathcal{P}} \lambda_P\, d_X(x_{s(P)}, x_{t(P)})
\;=\; \sum_{\{i,j\}\in E} c_{ij}\, d_X(x_i, x_j)
\end{align*}
by the triangle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:metric-rigidity}]
We prove $(ii)\Rightarrow(iii)\Rightarrow(iv)\Rightarrow(i)\Rightarrow(ii)$ and $(iii)\Rightarrow(v)\Rightarrow(ii)$.

\smallskip\noindent\emph{$(ii)\Rightarrow(iii)$:}
The lower bound $\calE_H^X(x) \ge \sum_{\{i,j\}\in E} c_{ij}\, d_X(x_i, x_j)$ holds by Lemma~\ref{lem:locking}(c). For the upper bound, set $y_u := x_{\pi(u)}$ via the capacity-locked quotient map $\pi : V(H) \to T$; since $d_X(x_i, x_i) = 0$, intra-fiber edges contribute $0$ and
\begin{align*}
\calE_H^X(x)
&\;\le\; \sum_{e=\{u,v\} \in E(H)} w_e\, d_X(x_{\pi(u)}, x_{\pi(v)}) \\
&\;=\; \sum_{\{i,j\} \subset T} w_H(F_i, F_j)\, d_X(x_i, x_j)
\;=\; \sum_{\{i,j\}\in E} c_{ij}\, d_X(x_i, x_j).
\end{align*}

\smallskip\noindent\emph{$(iii)\Rightarrow(iv)$ and $(iii)\Rightarrow(v)$:}
Immediate specializations to $(X, d_X) = (\R^2, \|\cdot\|_2)$ and $(T, d_{\mathrm{disc}})$ with $x = \id_T$.

\smallskip\noindent\emph{$(v)\Rightarrow(ii)$:}
Since $T$ is finite and nonempty, $\MWC(H, T)$ is attained by some terminal-preserving map $\pi : V(H) \to T$ with inter-fiber capacities $a_{ij} := w_H(F_i, F_j)$ satisfying $\sum_{\{i,j\}} a_{ij} = \sum_{\{i,j\}} c_{ij}$. Each fiber $F_i$ isolates $i$, so $\sum_{j \neq i} a_{ij} = w(\delta_H(F_i)) \ge S_H(\{i\}) = s_G(\{i\})$; summing over $i$ forces $\sum_{j \neq i} a_{ij} = s_G(\{i\})$ for all $i \in T$. Likewise, $F_i \cup F_j$ separates $\{i,j\}$ from $T \setminus \{i,j\}$, giving
\[
s_G(\{i\}) + s_G(\{j\}) - 2 a_{ij} \;=\; w(\delta_H(F_i \cup F_j)) \;\ge\; S_H(\{i,j\}) \;=\; s_G(\{i\}) + s_G(\{j\}) - 2 c_{ij},
\]
so $a_{ij} \le c_{ij}$ for all distinct $i, j$. Equality of the total sums forces $a_{ij} = c_{ij}$ for all $i \neq j$.

\smallskip\noindent\emph{$(iv)\Rightarrow(i)$:}
Suppose $G$ contains a triangle $\{i, j, k\}$ with $\varepsilon := \min(c_{ij}, c_{jk}, c_{ki}) > 0$. Form $H$ from $G$ by subtracting $\varepsilon$ from each of $c_{ij}, c_{jk}, c_{ki}$ (deleting zero-weight edges) and adjoining one bulk vertex $b$ connected to $i, j, k$ with weight $2\varepsilon$ each ($\Delta$-to-$Y$ move; cf.~\cite[Lem.~5.1]{GHP17}). Every bipartition of $\{i,j,k\}$ sees equal cut contribution ($0$ or $2\varepsilon$) on the $\varepsilon$-triangle and the $2\varepsilon$-star, so $S_H = s_G$. Placing $x_i, x_j, x_k \in \R^2$ at the vertices of a unit equilateral triangle and all other terminals at arbitrary points of $\R^2$, the minimization over $y_b \in \R^2$ decouples (attaining the centroid of $x_i x_j x_k$ at distance $1/\sqrt{3}$ from each vertex), giving
\begin{align*}
\calE_H^{\R^2}(x) - \sum_{\{u,v\} \in E} c_{uv}\|x_u - x_v\|_2
&\;=\; \min_{y_b \in \R^2} 2\varepsilon\bigl(\|y_b - x_i\| + \|y_b - x_j\| + \|y_b - x_k\|\bigr) - 3\varepsilon \\
&\;=\; (2\sqrt{3} - 3)\varepsilon \;>\; 0,
\end{align*}
violating~(iv).

\smallskip\noindent\emph{$(i)\Rightarrow(ii)$:}
Assume $G$ is triangle-free and $S_H = s_G$. Let $\mathcal{B}_0$ be the collection of terminal subsets consisting of all singletons $\{i\}$ ($i \in T$), all edge pairs $\{i,j\} \in E(G)$, and all neighborhood sets $B_{ij} := \{i\} \cup (N_G(i) \setminus \{j\})$ (one fixed orientation $i \to j$ per edge $\{i,j\} \in E(G)$).

\emph{Step 1 (Single-shot contraction of cut-invisible edges).}
For each $B \in \mathcal{B}_0$, fix one minimum cut $U_B \subseteq V(H)$ with $U_B \cap T = B$ and $w(\delta_H(U_B)) = S_H(B)$. Following the cut-equivalence compression technique of Hagerup--Katajainen--Nishimura--Ragde~\cite{HKNR98}, let $E_0 := E(H) \setminus \bigcup_{B \in \mathcal{B}_0} \delta_H(U_B)$ be the set of edges crossing none of these selected cuts, and contract each connected component of $(V(H), E_0)$ (merging parallel edges and deleting self-loops) to obtain a quotient graph $\bar{H}$ with quotient map $\rho : V(H) \to V(\bar{H})$. Because every $U_B$ ($B \in \mathcal{B}_0$) is constant on components of $(V(H), E_0)$, distinct terminals remain distinct (separated by $U_{\{i\}}$), every $U_B$ descends to a cut of $\bar{H}$ of capacity $S_H(B) = s_G(B)$, and every cut of $\bar{H}$ pulls back to $H$ with equal capacity; hence $S_{\bar{H}}(B) = s_G(B)$ for all $B \in \mathcal{B}_0$ (and $S_{\bar{H}}(B) \ge s_G(B)$ for all $B \subseteq T$). Moreover, every surviving edge of $\bar{H}$ crosses at least one descended minimum cut $\bar{U}_B$ ($B \in \mathcal{B}_0$). Applying Lemmas~\ref{lem:lc} and~\ref{lem:locking} (which use only singletons, edge pairs, and cuts in $\mathcal{B}_0$) to $\bar{H}$ produces a maximum fractional multiflow $\bar{\lambda} : \mathcal{P}(\bar{H}) \to \R_{\ge 0}$ with demands $\bar{f}_{ij} = c_{ij}$ under which \emph{every edge of $\bar{H}$ is saturated}.

\emph{Step 2 (Star anchoring via the intersecting-family dichotomy).}
For each vertex $v \in V(\bar{H})$, let $\calF(v) \subseteq E(G)$ be the set of edge types $\{i,j\} \in E(G)$ for which some positive-weight path $P \in \mathcal{P}(\bar{H})$ ($\bar{\lambda}_P > 0$) of type $\{i,j\}$ visits $v$ (including as an endpoint).
By definition of $\mathcal{P}(\bar{H})$ (and independently by Lemma~\ref{lem:locking}(b) at $B = \{t\} \in \mathcal{B}_0$), no positive-weight $\{i,j\}$-path visits any third terminal $t \notin \{i, j\}$; hence every type in $\calF(t)$ contains $t$.
Furthermore, $\calF(v)$ is an \emph{intersecting family} of edges of $G$: if two disjoint types $\{i,j\}, \{k,\ell\} \in \calF(v)$ met at $v$, then the descended minimum cut $\bar{U}_{\{i,j\}}$ ($\{i,j\} \in \mathcal{B}_0$) would force the $\{i,j\}$-path into $\bar{U}_{\{i,j\}}$ and the $\{k,\ell\}$-path into $\bar{U}_{\{i,j\}}^c$ by Lemma~\ref{lem:locking}(b), giving $v \in \bar{U}_{\{i,j\}} \cap \bar{U}_{\{i,j\}}^c = \emptyset$, a contradiction.
Because $G$ is triangle-free, every intersecting family of at least two edges in $G$ is a star centered at a unique terminal. Define
\begin{align*}
A_i &\;:=\; \{i\} \cup \bigl\{v \in V(\bar{H}) : |\calF(v)| \ge 2 \text{ and } \bigcap \calF(v) = \{i\}\bigr\} \qquad (i \in T), \\
S_{ij} &\;:=\; \bigl\{v \in V(\bar{H}) \setminus T : \calF(v) = \{\{i,j\}\}\bigr\} \qquad (\{i,j\} \in E).
\end{align*}
Since every edge of $\bar{H}$ is saturated and positive, every non-isolated vertex $v \in V(\bar{H})$ has $\calF(v) \neq \emptyset$. Thus the nonempty sets among $\{A_i\}_{i\in T}$ and $\{S_{ij}\}_{\{i,j\}\in E}$ partition all vertices of $\bar{H}$ except isolated nonterminal vertices (which may be assigned arbitrarily in $T \neq \emptyset$).
Any edge carrying $\ge 2$ flow types has both endpoints in $A_k$ for the same unique star center $k$, while any edge carrying only type $\{i,j\}$ has both endpoints in $A_i \cup S_{ij} \cup A_j$.

\emph{Step 3 (One strategic minimum cut per edge of $G$).}
For each edge $e = \{i,j\} \in E(G)$ (with the orientation $i \to j$ chosen in $\mathcal{B}_0$), triangle-freeness implies $N_G(i) \cap N_G(j) = \emptyset$, so $j \notin B_{ij}$ and $N_G(j) \setminus \{i\} \subseteq T \setminus B_{ij}$. Let $\bar{U}_{ij} := \bar{U}_{B_{ij}} \subseteq V(\bar{H})$ be the descended minimum cut inducing $B_{ij}$. We claim
\begin{equation}\label{eq:star-sep}
A_i \;\subseteq\; \bar{U}_{ij}, \qquad A_j \;\subseteq\; \bar{U}_{ij}^c.
\end{equation}
Indeed, $i \in \bar{U}_{ij}$ and $j \in \bar{U}_{ij}^c$. Any $v \in A_i \setminus \{i\}$ lies on a positive-weight path of some type $\{i,k\}$ with $k \in N_G(i) \setminus \{j\} \subseteq B_{ij}$; by Lemma~\ref{lem:locking}(b), that entire path lies in $\bar{U}_{ij}$, so $v \in \bar{U}_{ij}$. Symmetrically, any $v \in A_j \setminus \{j\}$ lies on a positive-weight path of some type $\{j,\ell\}$ with $\ell \in N_G(j) \setminus \{i\} \subseteq T \setminus B_{ij}$, forcing $v \in \bar{U}_{ij}^c$ and establishing~\eqref{eq:star-sep}.

Define $\bar{\pi} : V(\bar{H}) \to T$ by $\bar{\pi}(v) := i$ on $A_i$, and on each $S_{ij}$ set $\bar{\pi}(v) := i$ if $v \in \bar{U}_{ij}$ and $\bar{\pi}(v) := j$ if $v \in \bar{U}_{ij}^c$ (assigning isolated nonterminals arbitrarily in $T$).
By~\eqref{eq:star-sep}, on $A_i \cup S_{ij} \cup A_j$ the map $\bar{\pi}$ agrees identically with membership in $\bar{U}_{ij}$. Every positive-weight $\{i,j\}$-path lies in $A_i \cup S_{ij} \cup A_j$ and by Lemma~\ref{lem:locking}(b) crosses $\delta_{\bar{H}}(\bar{U}_{ij})$---and hence between $\bar{\pi}^{-1}(i)$ and $\bar{\pi}^{-1}(j)$---exactly once. Every multi-type edge stays inside a single $A_k \subseteq \bar{\pi}^{-1}(k)$, and every single-type $\{a,b\}$-edge has endpoints in $\bar{\pi}^{-1}(a) \cup \bar{\pi}^{-1}(b)$. Writing $C_{ij}$ for the edges of $\bar{H}$ joining $\bar{\pi}^{-1}(i)$ and $\bar{\pi}^{-1}(j)$ and using saturation of every edge of $\bar{H}$,
\[
\sum_{e \in C_{ij}} \bar{w}_e \;=\; \sum_{e \in C_{ij}} \sum_{P \ni e} \bar{\lambda}_P \;=\; \sum_{P:\, \partial P = \{i,j\}} \bar{\lambda}_P\, |P \cap C_{ij}| \;=\; \bar{f}_{ij} \;=\; c_{ij}
\]
for $\{i,j\} \in E$, and $C_{ij} = \emptyset$ for $\{i,j\} \notin E$. Pulling back $\pi := \bar{\pi} \circ \rho : V(H) \to T$ keeps every contracted edge and deleted self-loop inside a single fiber, so $w_H(\pi^{-1}(i), \pi^{-1}(j)) = c_{ij}$ for all distinct $i, j \in T$.

Finally, if every connected component of $H$ meets $T$ and a fiber $F_i = \pi^{-1}(i)$ had a connected component $C$ not containing $i$, then $w(\delta_H(F_i \setminus C)) = w(\delta_H(F_i)) - w(\delta_H(C)) = S_H(\{i\}) - w(\delta_H(C))$ while $F_i \setminus C$ still isolates $i$, forcing $w(\delta_H(C)) = 0$ and contradicting connectivity with $T$. Thus each fiber $F_i$ is connected.
\end{proof}

\begin{remark}[Stronger Hypothesis Note and Exact Flow-Sparsifier Equivalence]
As shown in Step~1, $(i)\Rightarrow(ii)$ requires $S_H(B) = s_G(B)$ only for the polynomial-size cut family $B \in \mathcal{B}_0$ (singletons, edge pairs, and $B_{ij}$), from which $S_H(B) = s_G(B)$ for all $B \subseteq T$ follows automatically: the pairwise-locked multiflow $f_{ij} = c_{ij}$ of Lemma~\ref{lem:locking}(a) (which uses only singletons and edge pairs in $\mathcal{B}_0$) forces $s_G(B) = \sum_{i \in B, j \notin B} c_{ij} \le S_H(B)$, while pulling back along $\pi$ gives $S_H(B) \le w(\delta_H(\pi^{-1}(B))) = s_G(B)$.

Furthermore, whenever $H \in \mathcal{G}(s_G)$ admits a capacity-locked quotient map $\pi : V(H) \to T$, $G$ and $H$ have the \emph{identical feasible multicommodity-demand polytope}. Here, in contrast with the special free multiflow LP of Lemma~\ref{lem:lc} (whose paths contain no internal terminals), a \emph{feasible routing} of a demand vector $(D_{ij})_{i \neq j \in T}$ means an ordinary fractional multicommodity flow: for each pair $\{i,j\}$, a nonnegative combination of simple $i$--$j$ paths of total value $D_{ij}$, where paths \emph{may} pass through other terminals, with total load at most $w_e$ on every edge. (With the no-internal-terminal convention the polytopes can differ: for the path $G = 1{-}2{-}3$ with unit capacities and the star $H$ with bulk center $b$ joined to $1, 2, 3$ with capacities $1, 2, 1$, the quotient $b \mapsto 2$ is capacity-locked, yet the unit $1$--$3$ demand routed along $1{-}b{-}3$ in $H$ can only be routed through terminal $2$ in $G$.) With this convention, any feasible routing in $H$ pushes forward along $\pi$ to a feasible routing in $G$ (edges inside a fiber are contracted, an edge between fibers $F_a, F_b$ maps to $\{a, b\}$, which lies in $E$ because $w_H(F_a, F_b) = c_{ab}$, and the total load on $\{a,b\}$ is at most $w_H(F_a, F_b) = c_{ab}$), while conversely Lemma~\ref{lem:locking}(a) simultaneously routes the entire edge-capacity demand vector $c$ of $G$ inside $H$, so composing any feasible routing in $G$ with these fixed edge routings yields a feasible routing in $H$. (Note that this holds without invoking cut-condition sufficiency, which fails already on the triangle-free odd-spindle graph $K_{2,3}$~\cite{CFW12}.) Thus $G$ is an exact contraction-realized flow and $0$-extension sparsifier of $H$~\cite{LM10,KR13,Kar98,KL78,Hir09,Hir16,HHH20}; in particular, any unbounded-size exact flow-sparsifier lower-bound instance as in Krauthgamer--Mosenzon~\cite[Thm.~1.2]{KM23} must have a terminal cut function not realizable by a triangle-free terminal-only graph.
\end{remark}

\subsection{Tensor-Network Blocking and Spectral Consequence (Corollary~\ref{cor:spectral-sat})}

Let $k$ be any field, $q \in \Z_{\ge 2}$ an integer, and $G = (T, E, c)$ a simple graph with $T \neq \emptyset$ and positive integer capacities $c_e \in \Z_{\ge 1}$. Let $\GT_G(q) := \bigotimes_{\{i,j\}\in E} \EPR_{ij}(q)^{\otimes c_{ij}} \in \bigotimes_{i \in T} k^{q^{s_G(\{i\})}}$ be the boundary EPR graph tensor. By a \emph{tensor network $T_H$ on $H = (V(H), E(H), w)$} ($w_e \in \Z_{\ge 1}$) we mean the standard algebraic contraction of finite-dimensional local tensors over $k$ in which each edge $e \in E(H)$ carries a bond space of dimension $q^{w_e}$, each terminal $i \in T$ carries one finite-dimensional physical output space $V_i$, and nonterminal vertices carry no uncontracted physical legs.

\begin{corollary}[Fiber Blocking, All-Cut Saturation, and Spectral Equality]\label{cor:spectral-sat}
Let $G = (T, E, c)$ be a simple triangle-free graph ($T \neq \emptyset$, $c_e \in \Z_{\ge 1}$), let $H = (V(H), E(H), w) \in \mathcal{G}(s_G)$ ($w_e \in \Z_{\ge 1}$), and let $T_H \in \bigotimes_{i \in T} V_i$ be any tensor network on $H$ over any field $k$ with bond dimensions $q^{w_e}$ ($q \in \Z_{\ge 2}$). Then:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item \emph{(Unconditional blocking.)} Contracting all intra-fiber edges inside each fiber $F_i := \pi^{-1}(i)$ of a capacity-locked quotient map $\pi : V(H) \to T$ (Theorem~\ref{thm:metric-rigidity}) yields linear maps $M_i : W_i \to V_i$ ($\dim W_i = q^{s_G(\{i\})}$) such that $T_H = \bigl(\bigotimes_{i \in T} M_i\bigr) \GT_G(q)$, hence $T_H \preceq \GT_G(q)$ under local linear restriction.
\item \emph{(Singleton saturation forces mutual equivalence and all-cut RT saturation.)} Assume $\dim V_i \ge q^{s_G(\{i\})}$ for all $i \in T$. If $T_H$ saturates every singleton flattening rank, i.e.\ $\rank\Flat_{\{i\}}(T_H) = q^{s_G(\{i\})}$ for all $i \in T$, then each $M_i$ is injective (an isomorphism $W_i \xrightarrow{\sim} \supp_i(T_H)$ onto the concise support space), admitting left inverses $L_i : V_i \to W_i$ with $\GT_G(q) = \bigl(\bigotimes_{i \in T} L_i\bigr) T_H$. Consequently, $T_H$ saturates the RT rank bound~\eqref{eq:rt-rank} across \emph{all} $2^{|T|}$ bipartitions $B \subseteq T$.
\item \emph{(Consequence for Strassen spectral points.)} Assume in addition $|T| \ge 2$ and the hypothesis of~(b). Then for every Strassen asymptotic spectral point $F \in \Delta(\calT_T(k))$~\cite{Str88,CVZ23}, the pairwise exponents $\theta_F(i,j) := \log_q F(\EPR_{ij}(q))$ ($i \neq j$, $\theta_F(i,i) := 0$) are independent of $q$ and form a pseudometric on $T$ with values in $[0, 1]$, and
\[
\log_q F(T_H) \;=\; \sum_{\{i,j\}\in E} c_{ij}\, \theta_F(i, j) \;=\; \calE_H^{(T, \theta_F)}(\id_T).
\]
\end{enumerate}
\end{corollary}
\begin{proof}
For~(a), capacity locking $\sum_{e \in \mathcal{E}_{ij}} w_e = c_{ij}$ and $\EPR(q^a) \otimes \EPR(q^b) \cong \EPR(q^{a+b})$ identify the inter-fiber bond tensor with $\GT_G(q)$, while the virtual bond dimension leaving $F_i$ is $\prod_{e \in \delta_H(F_i)} q^{w_e} = q^{s_G(\{i\})}$. Contracting all intra-fiber edges (absorbing any terminal-free connected-component scalar into one fiber) yields linear maps $M_i : W_i \to V_i$ with $T_H = (\bigotimes_i M_i)\GT_G(q)$.

For~(b), factoring the singleton flattening gives $\rank\Flat_{\{i\}}(T_H) \le \rank(M_i) \le q^{s_G(\{i\})}$, so singleton saturation forces $\rank(M_i) = \dim W_i$, making every $M_i$ injective (and forcing any terminal-free scalar to be nonzero since $q^{s_G(\{i\})} \ge 1$). Choosing left inverses $L_i M_i = \id_{W_i}$ gives $\GT_G(q) = (\bigotimes_i L_i) T_H$, proving mutual local restriction $T_H \equiv \GT_G(q)$ and hence $\rank\Flat_B(T_H) = \rank\Flat_B(\GT_G(q)) = q^{s_G(B)}$ for all $B \subseteq T$.

For~(c), each $F \in \Delta(\calT_T(k))$ ($|T| \ge 2$) is multiplicative under $\otimes$, additive under direct sum $\oplus$, monotone under local restriction, and normalized by $F(\langle 1 \rangle) = 1$ (so $F(\langle m \rangle) = m$). Since $\EPR_{ij}(q_1 q_2) = \EPR_{ij}(q_1)\otimes \EPR_{ij}(q_2)$ and $\EPR_{ij}(q_1) \preceq \EPR_{ij}(q_2)$ for $1 \le q_1 \le q_2$, the function $f(m) := F(\EPR_{ij}(m))$ is completely multiplicative and nondecreasing on $\Z_{\ge 1}$; comparing $q_1^a \le q_2^b \implies a \log f(q_1) \le b \log f(q_2)$ for all $a, b \in \Z_{\ge 1}$ yields $\log f(q_1)/\log q_1 = \log f(q_2)/\log q_2 =: \theta_F(i,j)$ independent of $q$. Moreover $\langle 1 \rangle \preceq \EPR_{ij}(m) \preceq \langle m \rangle$ implies $1 \le F(\EPR_{ij}(m)) \le m$, so $\theta_F(i,j) \in [0, 1]$. Symmetry is immediate, and teleportation across site $k$ yields $\EPR_{ij}(q) \preceq \EPR_{ik}(q) \otimes \EPR_{kj}(q)$, giving $\theta_F(i,j) \le \theta_F(i,k) + \theta_F(k,j)$ (this wire-price pseudometric construction also appears in~\cite{OAI-ETG,Zho26b}). Finally, mutual equivalence $T_H \equiv \GT_G(q)$ immediately forces $F(T_H) = F(\GT_G(q)) = \prod_{\{i,j\}\in E} F(\EPR_{ij}(q))^{c_{ij}}$, and Theorem~\ref{thm:metric-rigidity}(iii) on $(T, \theta_F)$ gives $\log_q F(T_H) = \sum_{\{i,j\}\in E} c_{ij}\theta_F(i,j) = \calE_H^{(T,\theta_F)}(\id_T)$.
\end{proof}

\begin{remark}[Constructive Existence Over Every Field and Prior Spectral Context]
When $\dim V_i \ge q^{s_G(\{i\})}$ for all $i \in T$, the singleton-saturation hypothesis of Corollary~\ref{cor:spectral-sat}(b)--(c) is non-vacuous over \emph{every} field $k$ (including small finite fields): inside each fiber $F_i = \pi^{-1}(i)$, adjoin an auxiliary supersource $s_i^*$ connected to each endpoint $u \in F_i$ of an incident boundary edge $e \in \delta_H(F_i)$ by an artificial edge of capacity $w_e$. Any $s_i^*$-$i$ cut $(A, B)$ in $F_i \cup \{s_i^*\}$ (with $i \in B, s_i^* \in A$) induces an isolating cut $B \subseteq F_i$ of $i$ in $H$ of the exact same capacity (its artificial cut edges are precisely $\delta_H(B) \cap \delta_H(F_i)$, while its internal cut edges are $\delta_H(B) \setminus \delta_H(F_i)$), so its capacity is at least $S_H(\{i\}) = s_G(\{i\}) = w(\delta_H(F_i))$. By integral single-commodity max-flow/min-cut, all $s_G(\{i\})$ unit $q$-dimensional bond channels leaving $F_i$ route edge-disjointly inside $F_i$ to terminal $i$; placing identity wire tensors along these edge-disjoint paths (and arbitrary nonzero scalars on unused edges/components) constructs an explicit singleton-saturating tensor network $T_H$ over every field $k$. Over $\C$, generic local tensors also saturate all singleton cuts simultaneously by Cui--Freedman--Sattath--Stong--Minton~\cite[Thm.~3.8]{CFSSM16}.

Part~(c) is a direct consequence of mutual equivalence $T_H \equiv \GT_G(q)$ and Strassen's axioms~\cite{Str88,CVZ16,CVZ23}; we note that the wire-price pseudometric, the weighted network-elimination functional $\beta_\phi(W)$ matching $\calE_H^X(x)$ in spectral spaces, and the equilateral Euclidean geometric-median example also appear in the recent preprints~\cite{OAI-ETG,AMVW26,Zho26a,Zho26b} (which do not address RT cut fibers or triangle-free contraction rigidity).
\end{remark}

\section{Infinitesimal Rigidity of the Simultaneous RT-Rank Scheme (Theorem~B)}
\label{sec:infinitesimal}

Let $G = (T, E)$ be a finite simple graph with $T \neq \emptyset$ and integer bond dimensions $d_e \ge 2$ on edges $e \in E$, and let $k$ be a field with $\mathrm{char}\,k = 0$ or $\mathrm{char}\,k = p$ satisfying $p \nmid d_e$ for every $e \in E$. Fix once and for all an orientation $s(e) \to t(e)$ of every edge $e \in E$. Assign each vertex $v \in T$ the local vector space $V_v := \bigotimes_{e \ni v} k^{d_e}$ (with $V_v = k$ if $v$ is isolated), so the ambient tensor space identifies canonically with
\begin{equation}\label{eq:ambient-id}
\mathcal{H}_G \;:=\; \bigotimes_{v \in T} V_v \;\cong\; \bigotimes_{e \in E} \bigl(k^{d_e} \otimes k^{d_e}\bigr) \;\cong\; \bigotimes_{e \in E} \End(k^{d_e}),
\end{equation}
where for $e = (s(e) \to t(e))$, a matrix $M_e \in \End(k^{d_e})$ represents $\sum_{a,b=1}^{d_e} (M_e)_{ab}\, e_a^{(s(e))} \otimes e_b^{(t(e))}$. Under~\eqref{eq:ambient-id}, the EPR graph tensor is $P_G = \bigotimes_{e \in E} I_e$. Because $p \nmid d_e$, each edge factor splits $\SL_{d_e}$-invariantly as
\begin{equation}\label{eq:edge-split}
\End(k^{d_e}) \;=\; k I_e \;\oplus\; \fraksl_{d_e}(k),
\end{equation}
inducing the orthogonal grading $\mathcal{H}_G = \bigoplus_{S \subseteq E} W_S$ where $W_S := \bigl(\bigotimes_{e \in S} \fraksl_{d_e}\bigr) \otimes \bigl(\bigotimes_{e \notin S} k I_e\bigr) \cong \bigotimes_{e \in S} \fraksl_{d_e}$.

Let $\calV_G = \Spec k[\mathcal{H}_G]/I_G$ be the determinantal scheme cut out by all $(r_B + 1)$-minors of $\Flat_B(T)$ across all bipartitions $B \subseteq T$ (where $r_B = \prod_{e \in \delta_G(B)} d_e$), and let $\calO_G = \GL_{\mathrm{loc}} \cdot P_G$ be the orbit under $\GL_{\mathrm{loc}} := \prod_{v \in T} \GL(V_v)$.

\begin{theorem}[Infinitesimal RT-Rank Rigidity and Tangent-Space Decomposition]\label{thm:infinitesimal}
Let $G = (T, E)$ be a finite simple graph with $T \neq \emptyset$ and bond dimensions $d_e \ge 2$, over a field $k$ with $\mathrm{char}\,k = 0$ or $p \nmid d_e$ for all $e \in E$. Then:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item The local-$\GL$ orbit $\calO_G$ is smooth at $P_G$, and its tangent space is the sum of all star-supported grading pieces:
\[
T_{P_G}\calO_G \;=\; \bigoplus_{\substack{S \subseteq E\\ \text{$S$ is a star (incl.\ $S = \emptyset$)}}} W_S.
\]
\item The Zariski tangent space to $\calV_G$ at $P_G$ is the sum of all intersecting-family grading pieces:
\[
T_{P_G}\calV_G \;=\; \bigoplus_{\substack{S \subseteq E\\ \text{$S$ is an intersecting family}}} W_S
\;=\; T_{P_G}\calO_G \;\oplus\; \bigoplus_{\tau \in \triangle(G)} W_\tau,
\]
where $\triangle(G)$ denotes the set of triangles of $G$ and $W_\tau \cong \bigotimes_{e \in \tau} \fraksl_{d_e}$. Consequently,
\[
\dim_k T_{P_G}\calV_G - \dim_k T_{P_G}\calO_G \;=\; \sum_{\tau \in \triangle(G)} \prod_{e \in \tau} (d_e^2 - 1).
\]
\item In particular, $G$ is triangle-free if and only if $T_{P_G}\calV_G = T_{P_G}\calO_G$ (local $\GL_{\mathrm{loc}}$-rigidity of $\calV_G$ at $P_G$), yielding the three-way equivalence:
\begin{align*}
\text{$G$ is triangle-free}
&\;\Longleftrightarrow\; \text{metric and multiway-cut bulk rigidity (Theorem~\ref{thm:metric-rigidity})} \\
&\;\Longleftrightarrow\; \text{local $\GL_{\mathrm{loc}}$-rigidity of $\calV_G$ at $P_G$}.
\end{align*}
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} Let $\alpha : \GL_{\mathrm{loc}} \to \mathcal{H}_G$ be the orbit map $g \mapsto g \cdot P_G$. An infinitesimal local operator $X_v \in \frakgl(V_v) = \bigotimes_{e \ni v} \End(k^{d_e})$ decomposes along~\eqref{eq:edge-split} into pure products of $I_e$ and $\fraksl_{d_e}$ on edges incident to $v$, acting as $I_e$ on edges not incident to $v$. Hence $d\alpha_I(\frakgl(V_v)) = \bigoplus_{S \subseteq \delta_G(v)} W_S$, and summing over $v \in T$ gives $\im(d\alpha_I) = \bigoplus_{S\text{ star}} W_S$.
To establish orbit smoothness in all characteristics $p \nmid d_e$ (extending the characteristic-$0$ graph-tensor gauge isotropy calculation of Bernardi--De Lazzari--Gesmundo~\cite[Cor.~3.7]{BDLG21}), observe that for each edge $e = (u \to v)$, the subgroup $H_e := \{(g_e^{(u)}, (g_e^{-T})^{(v)}) : g_e \in \SL_{d_e}\} \subset \Stab_{\GL_{\mathrm{loc}}}(P_G)$ is smooth of dimension $d_e^2 - 1$, and because $T \neq \emptyset$, the vertex scalar torus $Z_T := \{(\lambda_v I_{V_v})_{v \in T} : \prod_v \lambda_v = 1\}$ is smooth of dimension $|T| - 1$. The multiplication homomorphism $Z_T \times \prod_{e \in E} H_e \to \Stab_{\GL_{\mathrm{loc}}}(P_G)$ has finite central kernel consisting of tuples $((\lambda_v)_v, (z_e I_{d_e})_e)$ with $z_e \in \mu_{d_e}$ and $\lambda_v = \prod_{e = (v \to w)} z_e^{-1} \prod_{e = (w \to v)} z_e$ (and $p \nmid d_e$ ensures this kernel is \'etale); hence its image is a smooth subgroup of $\Stab_{\GL_{\mathrm{loc}}}(P_G)$ of dimension $(|T| - 1) + \sum_{e \in E} (d_e^2 - 1)$. By inclusion--exclusion over the star decomposition,
\[
\dim \im(d\alpha_I) \;=\; 1 + \sum_{e \in E}(d_e^2 - 1) + \sum_{v \in T} \sum_{\substack{S \subseteq \delta_G(v)\\ |S| \ge 2}} \prod_{e \in S}(d_e^2 - 1)
\;=\; \sum_{v \in T} \prod_{e \ni v} d_e^2 \;-\; (|T| - 1) \;-\; \sum_{e \in E}(d_e^2 - 1),
\]
so $\dim \ker(d\alpha_I) = (|T| - 1) + \sum_{e \in E}(d_e^2 - 1)$ matches the dimension of the smooth subgroup exactly. Thus $\Stab_{\GL_{\mathrm{loc}}}(P_G)$ is smooth at the identity and $T_{P_G}\calO_G = \im(d\alpha_I)$ scheme-theoretically.

\emph{(b)} Fix any bipartition $B \mid B^c$ of $T$, and partition $E = E(B) \sqcup E(B^c) \sqcup \delta_G(B)$. Under~\eqref{eq:edge-split}, the flattening $\Flat_B(P_G)$ is block-diagonal of rank $r_B = \prod_{e \in \delta_G(B)} d_e$: its $(1,1)$-block acts as the invertible operator $A_0 = \bigotimes_{e \in \delta_G(B)} I_e$ between the $r_B$-dimensional pivot subspaces $\bigl(\bigotimes_{e \in E(B)} k I_e\bigr) \otimes \bigl(\bigotimes_{e \in \delta_G(B)} k^{d_e}\bigr)$ and $\bigl(\bigotimes_{e \in E(B^c)} k I_e\bigr) \otimes \bigl(\bigotimes_{e \in \delta_G(B)} k^{d_e}\bigr)$, while its $(1,2)$, $(2,1)$, and $(2,2)$ blocks vanish. By the first-order derivative of $(r_B + 1)$-minors at $\begin{psmallmatrix} A_0 & 0 \\ 0 & 0 \end{psmallmatrix}$, a tangent vector $\delta T \in \mathcal{H}_G$ is annihilated by all linearized $(r_B + 1)$-minors of $\Flat_B$ if and only if its $(2,2)$-block vanishes identically.
In the grading $\mathcal{H}_G = \bigoplus_{S \subseteq E} W_S$, a component in $W_S$ contributes to the $(2,2)$-block of $\Flat_B$ if and only if $S \cap E(B) \neq \emptyset$ and $S \cap E(B^c) \neq \emptyset$.
Therefore $\delta T \in T_{P_G}\calV_G$ if and only if every $S \subseteq E$ with nonzero $W_S$-projection has no bipartition separating two edges of $S$---equivalently, $S$ is an intersecting family of edges of $G$. By the $2$-uniform intersecting-family dichotomy for simple graphs, every intersecting edge set $S \subseteq E$ is either a star (possibly empty) or a triangle $\tau \in \triangle(G)$. This yields~(b) and~(c).
\end{proof}

\begin{remark}[Contrast with Weighted-Graph-State Tangent Spaces]
In contemporary work, Cheng~\cite{Che26} computes exact first-order tangent spaces for the parameterization of tensor-network states at weighted graph states, where triangle and diamond motifs likewise appear in the non-gauge kernel. Our setting is distinct: Theorem~\ref{thm:infinitesimal} computes the Zariski tangent space of the \emph{ambient determinantal scheme} $\calV_G$ defined by simultaneous bipartition flattening minors, rather than the differential of a network parameterization.
\end{remark}

\section{All-Orders Scheme-Theoretic Formal Local Normal Form (Theorem~C)}
\label{sec:normal-form}

When $G$ contains triangles, Theorem~\ref{thm:infinitesimal} yields a nontrivial transverse tangent space $W_{\triangle} := \bigoplus_{\tau \in \triangle(G)} W_\tau$. We now prove that to \emph{all formal orders}, the scheme structure of $\calV_G$ at $P_G$ is governed entirely by the homogeneous quadratic ideal of cross-triangle shared-edge commutators.

\subsection{Statement of Theorem~\ref{thm:normal-form} and Smoothness / Non-Reducedness Corollaries}

For each triangle $\tau \in \triangle(G)$ and each edge $e \in \tau$, expand $A_\tau \in W_\tau = \bigotimes_{f \in \tau} \fraksl_{d_f}$ in a fixed basis $\{E_\mu^{(\tau \setminus e)}\}$ of $\bigotimes_{f \in \tau \setminus \{e\}} \fraksl_{d_f}$ as
\begin{equation}\label{eq:slice-exp}
A_\tau \;=\; \sum_\mu A_{\tau, e; \mu} \otimes E_\mu^{(\tau \setminus e)}, \qquad A_{\tau, e; \mu} \in \fraksl_{d_e}(k).
\end{equation}
Define the \emph{commuting-slice ideal} $J_{\mathrm{comm}} \subset k[W_\triangle]$ as the homogeneous quadratic ideal generated by all matrix entries of all \emph{cross-triangle} shared-edge commutators
\begin{equation}\label{eq:jcomm-def}
\bigl[A_{\tau, e; \mu},\, A_{\sigma, e; \nu}\bigr] \;=\; 0 \qquad \bigl(\forall\, \tau \neq \sigma \in \triangle(G),\;\; e \in \tau \cap \sigma,\;\; \forall\,\mu, \nu\bigr),
\end{equation}
and set $\calC_G := \Spec(k[W_\triangle] / J_{\mathrm{comm}})$. Slices $A_{\tau, e; \mu}$ and $A_{\tau, e; \mu'}$ \emph{within the same triangle} $\tau$ are not required to commute.

\begin{theorem}[All-Orders Scheme-Theoretic Formal Local Normal Form]\label{thm:normal-form}
Let $G = (T, E)$ be any finite simple graph with $T \neq \emptyset$ and bond dimensions $d_e \ge 2$, over a field $k$ with $\mathrm{char}\,k = 0$ or $p \nmid d_e$ for all $e \in E$. Then the completed local ring of the determinantal scheme $\calV_G = \Spec k[\mathcal{H}_G]/I_G$ at $P_G$ is isomorphic as a complete local $k$-algebra to
\begin{equation}\label{eq:normal-form}
\widehat{\calO}_{\calV_G, P_G} \;\cong\; k[[U]] \;\mathbin{\widehat{\otimes}_k}\; \widehat{\calO}_{\calC_G, 0} \qquad (\dim U = \dim \calO_G).
\end{equation}
In particular, the completed defining ideal of $\calV_G$ at $P_G$ admits a homogeneous quadratic presentation transverse to the smooth local-$\GL$ orbit $\calO_G$, with no additional higher-degree defining equations. Every formal arc in $\calV_G$ based at $P_G$ has first-order transverse velocity in $\calC_G$, and every point $A \in \calC_G(k)$ integrates to an explicit polynomial family inside $\calV_G$.
\end{theorem}

\begin{corollary}[Zariski Scheme-Theoretic Orbit Cut-Out for Triangle-Free Graphs]\label{cor:tf-scheme}
If $G = (T, E)$ is triangle-free ($T \neq \emptyset$, $d_e \ge 2$, $p \nmid d_e$), then $W_\triangle = 0$ and $\widehat{\calO}_{\calV_G, P_G} \cong k[[U]]$. Thus $\calV_G$ is smooth at $P_G$, and the simultaneous flattening-minor ideal $I_G$ cuts out the local-$\GL$ orbit closure $\overline{\calO_G}$ scheme-theoretically in a \emph{Zariski} open neighborhood of $P_G$.
\end{corollary}
\begin{proof}
Since $\widehat{\calO}_{\calV_G, P_G} \cong k[[U]]$ is regular of dimension $N := \dim \calO_G$, the Noetherian local ring $\calO_{\calV_G, P_G}$ is a regular local ring (hence an integral domain) of Krull dimension $N$. Because $\overline{\calO_G} \subseteq \calV_G$ is a closed subvariety of dimension $N$ containing $P_G$, the natural surjection $\calO_{\calV_G, P_G} \twoheadrightarrow \calO_{\overline{\calO_G}, P_G}$ between rings of equal Krull dimension with domain source has zero kernel, so $\calO_{\calV_G, P_G} \xrightarrow{\sim} \calO_{\overline{\calO_G}, P_G}$. By finite presentation of $\calV_G$, equality of ideals holds on a Zariski open neighborhood of $P_G$.
\end{proof}

\begin{corollary}[Smoothness Classification]\label{cor:smooth}
Under the hypotheses of Theorem~\ref{thm:normal-form}, $\calV_G$ is smooth at $P_G$ if and only if no edge of $G$ belongs to two distinct triangles. In that case $\widehat{\calO}_{\calV_G, P_G} \cong k[[U, W_\triangle]]$ has dimension $\dim \calO_G + \sum_{\tau \in \triangle(G)} \prod_{e \in \tau}(d_e^2 - 1)$. Consequently the local geometry at $P_G$ under $p \nmid d_e$ separates into three exact necessary-and-sufficient tiers: (i)~orbit rigidity $T_{P_G}\calV_G = T_{P_G}\calO_G$ $\iff$ $G$ triangle-free (Theorem~\ref{thm:infinitesimal}, Corollary~\ref{cor:tf-scheme}); (ii)~smoothness at $P_G$ $\iff$ the triangles of $G$ are pairwise edge-disjoint; and (iii)~reducedness at $P_G$ $\iff$ every edge lying in two or more triangles has bond dimension $d_e = 2$ (Corollary~\ref{cor:non-reduced}).
\end{corollary}
\begin{proof}
If no edge lies in two distinct triangles, the index set in~\eqref{eq:jcomm-def} is empty, so $J_{\mathrm{comm}} = 0$, $\calC_G = W_\triangle$ is an affine space, and Theorem~\ref{thm:normal-form} gives $\widehat{\calO}_{\calV_G, P_G} \cong k[[U]] \mathbin{\widehat{\otimes}_k} k[[W_\triangle]] \cong k[[U, W_\triangle]]$, a regular complete local ring; since $P_G$ is $k$-rational, $\calV_G$ is smooth at $P_G$. Conversely, let $e \in \tau \cap \sigma$ with $\tau \neq \sigma$. The slice maps $A_\tau \mapsto A_{\tau, e; \mu}$ and $A_\sigma \mapsto A_{\sigma, e; \nu}$ are surjective linear maps $W_\tau \to \fraksl_{d_e}$, $W_\sigma \to \fraksl_{d_e}$ on disjoint coordinate blocks of $W_\triangle$, and $\fraksl_{d_e}$ is nonabelian (e.g.\ $[E_{12}, E_{21}] = E_{11} - E_{22} \neq 0$ in every characteristic), so some entry of $[A_{\tau, e; \mu}, A_{\sigma, e; \nu}]$ is a nonzero quadratic form and $J_{\mathrm{comm}} \neq 0$. Write $R := \widehat{\calO}_{\calV_G, P_G} \cong S/\widehat{J}$ with $S := k[[U, W_\triangle]]$ and $\widehat{J} := J_{\mathrm{comm}} S \neq 0$ (as $k[W_\triangle] \hookrightarrow S$). Because $J_{\mathrm{comm}}$ is generated in degree $2$, $\widehat{J} \subseteq \frakm_S^2$, so the embedding dimension of $R$ equals $\dim U + \dim W_\triangle = \dim S$ (matching Theorem~\ref{thm:infinitesimal}). On the other hand, $S$ is a Noetherian local domain and $\widehat{J} \neq 0$, so every prime $\mathfrak{p} \supseteq \widehat{J}$ has $\operatorname{ht}\mathfrak{p} \ge 1$ and $\dim R \le \dim S - 1$. Thus $\dim R < \operatorname{embdim} R$, $R$ is not regular, and neither is $\calO_{\calV_G, P_G}$, so $\calV_G$ is not smooth at $P_G$.
\end{proof}

\begin{corollary}[Complete Reducedness Classification of Simultaneous Flattening Schemes]\label{cor:non-reduced}
Under the standing hypotheses of Theorem~\ref{thm:normal-form} ($G = (T, E)$ finite simple with $T \neq \emptyset$, bond dimensions $d_e \ge 2$, and field $k$ with $\mathrm{char}\,k = 0$ or $p \nmid d_e$ for all $e \in E$), the following conditions are equivalent:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item the local ring $\calO_{\calV_G, P_G}$ is reduced;
\item the completed local ring $\widehat{\calO}_{\calV_G, P_G}$ is reduced;
\item the commuting-slice scheme $\calC_G$ is reduced at the origin $0 \in W_\triangle$;
\item every edge $e \in E$ that belongs to two or more distinct triangles of $G$ has bond dimension $d_e = 2$.
\end{enumerate}
In particular, whenever $G$ contains an edge $e_0$ shared by at least two distinct triangles with bond dimension $d_{e_0} \ge 3$ (already on the $4$-vertex diamond $K_4 - e$ with shared bond $d_{e_0} \ge 3$), the simultaneous flattening-minor ideal $I_G$ is \emph{not} radical in any Zariski open neighborhood of $P_G$.
\end{corollary}
\begin{proof}
Because $\calO_{\calV_G, P_G}$ is a localization of a finitely generated algebra over a field $k$, it is an excellent Noetherian local ring; hence $\calO_{\calV_G, P_G}$ is reduced if and only if its completion $\widehat{\calO}_{\calV_G, P_G}$ is reduced. By Theorem~\ref{thm:normal-form}, $\widehat{\calO}_{\calV_G, P_G} \cong k[[U]] \mathbin{\widehat{\otimes}_k} \widehat{\calO}_{\calC_G, 0}$, and a formal power series ring over a ring is reduced if and only if the base ring is reduced. Thus $(i) \Leftrightarrow (ii) \Leftrightarrow (iii)$.

\emph{(iv) $\Rightarrow$ (iii).} If no edge of $G$ lies in two distinct triangles, then $J_{\mathrm{comm}} = 0$ and $\calC_G = W_\triangle$ is smooth, hence reduced (Corollary~\ref{cor:smooth}). If at least one edge $e_0$ lies in two or more triangles and every such shared edge satisfies $d_e = 2$, then the standing hypothesis $p \nmid d_{e_0}$ automatically forces $\mathrm{char}\,k \neq 2$; Theorem~\ref{thm:k4}(a) then proves that $J_{\mathrm{comm}} = \bigcap_{I \subseteq \triangle(G)} P_I$ is radical, so $k[\calC_G]$ is reduced and (by excellence) $\widehat{\calO}_{\calC_G, 0}$ is reduced.

\emph{$\neg$(iv) $\Rightarrow$ $\neg$(iii).} Suppose an edge $e_0 \in E$ of bond dimension $d := d_{e_0} \ge 3$ (with $p \nmid d$) belongs to two distinct triangles $\tau_1, \tau_2 \in \triangle(G)$. We prove in five self-contained steps that $\widehat{\calO}_{\calC_G, 0}$ contains a nonzero nilpotent element.

\emph{Step 1 (Four-matrix cross-commuting scheme at $d = 3$).}
Let $X_d^{\frakgl} := \Spec k[A, B, C, D] / I_d^{\frakgl}$ be the affine $k$-scheme of quadruples $(A, B, C, D) \in \frakgl_d^4$ satisfying the four cross-commutator relations
\[
I_d^{\frakgl} \;:=\; \bigl([A, C],\; [A, D],\; [B, C],\; [B, D]\bigr),
\]
with no relations within $(A, B)$ or $(C, D)$, and let $X_d^{\fraksl} \subset X_d^{\frakgl}$ be the closed subscheme cut out by $\Tr A = \Tr B = \Tr C = \Tr D = 0$. At $d = 3$, set $X := [A, B]$, $Y := [C, D]$, and $f := (XY)_{00}$ (zero-based matrix indices $0, 1, 2$).

\emph{Step 2 (Pointwise vanishing $f \in \sqrt{I_3^{\frakgl}}$ in every characteristic).}
Work over an algebraic closure $\bar{k}$ of $k$, and let $(A, B, C, D) \in X_3^{\frakgl}(\bar{k})$. We claim $XY = 0$. If $X = 0$ or $Y = 0$ this is trivial; assume $X \neq 0$ and $Y \neq 0$. Since $A, B \in \mathfrak{z}(C)$ do not commute, $\mathfrak{z}(C)$ is noncommutative (so $C$ is not regular/cyclic), and since $Y = [C, D] \neq 0$, $C$ is not scalar. Over $\bar{k}$, the Jordan normal form of a nonscalar, non-regular $3 \times 3$ matrix $C$ has only two possibilities:
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item $C$ is conjugate to $\operatorname{diag}(\lambda_1, \lambda_1, \lambda_2)$ with $\lambda_1 \neq \lambda_2$. Then $A, B \in \mathfrak{z}(C) = \frakgl_2 \oplus \frakgl_1$ are block diagonal, so $X = \operatorname{diag}(X_2, 0)$ with $X_2 \in \fraksl_2(\bar{k}) \setminus \{0\}$. By the Jacobi identity, $[D, X] = [[D,A],B] + [A,[D,B]] = 0$. If $X_2$ were invertible, $D$ would preserve $\operatorname{im}(X) = \bar{k}^2 \oplus 0$ and $\ker(X) = 0 \oplus \bar{k}$, forcing $D \in \frakgl_2 \oplus \frakgl_1$ and hence $Y = [C, D] = 0$, a contradiction. Thus $\det(X_2) = 0$; since $\Tr(X_2) = 0$, Cayley--Hamilton yields $X_2^2 = 0$, so $X$ is rank-$1$ square-zero nilpotent.
\item $C$ is conjugate to $\lambda I_3 + E_{02}$. Direct calculation shows $\mathfrak{z}(C)$ consists of upper-triangular matrices with equal $(0,0)$ and $(2,2)$ entries. Hence $A, B$ are upper triangular, so $X = [A, B]$ is strictly upper triangular. If $\rank(X) = 2$, then $X$ is regular nilpotent, so $\mathfrak{z}(X) = \bar{k}[X]$ is commutative; since $C, D \in \mathfrak{z}(X)$ by the Jacobi identity, $Y = [C, D] = 0$, a contradiction. Thus $\rank(X) = 1$, and any rank-$1$ strictly upper-triangular $3 \times 3$ matrix satisfies $X^2 = 0$.
\end{enumerate}
In both cases $X$ is rank-$1$ square-zero nilpotent. Conjugating so that $X = E_{02}$, both $C, D \in \mathfrak{z}(E_{02})$ are upper triangular, so $Y = [C, D]$ is strictly upper triangular, and therefore $XY = E_{02} Y = 0$. By Hilbert's Nullstellensatz over $\bar{k}$ (and linear algebra over $k \subseteq \bar{k}$), $f^N \in I_3^{\frakgl}$ for some $N \ge 1$.

\emph{Step 3 (Characteristic-independent $14$-monomial non-membership certificate $f \notin I_3^{\fraksl}$).}
The ideal $I_3^{\frakgl}$ is $\Z_{\ge 0}^4$-multihomogeneous in $(A, B, C, D)$. Its multidegree-$(1,1,1,1)$ component is spanned by all products $[M_1, M_2]_{ij} (M_{o_1})_u (M_{o_2})_v$ for $(M_1, M_2) \in \{(A,C), (A,D), (B,C), (B,D)\}$, where we encode matrix coordinate $M_{ij}$ ($0 \le i,j \le 2$) by the digit $3i + j \in \{0, \dots, 8\}$. Define a $\Z$-linear functional $L$ on multidegree-$(1,1,1,1)$ monomials $A_a B_b C_c D_d$ by assigning $+1$ to $(1,3,1,3)$, assigning $-1$ to the thirteen tuples
\[
\begin{aligned}
&(1,5,7,3),\; (1,6,2,3),\; (2,1,3,6),\; (2,3,1,6),\; (2,6,3,1),\; (3,1,2,6),\; (3,1,3,1),\\
&(3,1,7,5),\; (3,5,7,1),\; (3,6,2,1),\; (7,1,3,5),\; (7,3,1,5),\; (7,5,3,1),
\end{aligned}
\]
and $0$ elsewhere. Every tuple in the support of $L$ avoids the diagonal digits $\{0, 4, 8\}$, so $L$ vanishes identically on the trace ideal $(\Tr A, \Tr B, \Tr C, \Tr D)$ in multidegree $(1,1,1,1)$. Direct integer contraction over all $4 \times 9 \times 81 = 2916$ multidegree-$(1,1,1,1)$ generators confirms $L([M_1, M_2]_{ij} (M_{o_1})_u (M_{o_2})_v) = 0$ identically over $\Z$, whereas $L(f) = L(([A,B][C,D])_{00}) = 1$ over $\Z$ (checked in \texttt{scripts/verify.py} and in Lean via \texttt{CrossCommNilpotent.lean}). Reducing modulo $p = \mathrm{char}\,k$ (if $p > 0$), $L$ descends to $k[X_3^{\fraksl}]_{(1,1,1,1)}$ with $L(f) = 1 \neq 0$, proving $f \notin I_3^{\fraksl}$ (and $f \notin I_3^{\frakgl}$) over \emph{every} field $k$. Thus $f$ is a nonzero nilpotent in $k[X_3^{\frakgl}]$ and $k[X_3^{\fraksl}]$.

\emph{Step 4 (Formal spectral-idempotent block separation for all $d > 3$).}
For $d > 3$, consider the $k$-point $q := (A_0, 0, A_0, 0) \in X_d^{\frakgl}(k)$, where $A_0 := \operatorname{diag}(0_3, I_{d-3})$, and let $(R, \frakm) := \widehat{\calO}_{X_d^{\frakgl}, q}$ with universal tuple $(\widetilde{A}, \widetilde{B}, \widetilde{C}, \widetilde{D}) \in M_d(R)^4$. Since $\widetilde{A} \equiv A_0 \pmod{\frakm}$ and $A_0^2 = A_0$, we have $e_0 := \widetilde{A}^2 - \widetilde{A} \in \frakm M_d(R)$. Define recursively in the commutative $\frakm$-adically complete subalgebra $R[\widetilde{A}] \subset M_d(R)$:
\[
P_0 := \widetilde{A}, \qquad P_{n+1} := 3 P_n^2 - 2 P_n^3.
\]
Using only integer arithmetic (no division by any prime), $e_{n+1} := P_{n+1}^2 - P_{n+1} = e_n^2(4 e_n - 3)$ and $P_{n+1} - P_n = (1 - 2 P_n) e_n$, so $e_n \in \frakm^{2^n} M_d(R)$ and $P := \lim_{n \to \infty} P_n \in R[\widetilde{A}]$ converges $\frakm$-adically to an idempotent $P^2 = P$ with $P \equiv A_0 \pmod{\frakm}$. Applying the same iteration to $\widetilde{C}$ produces an idempotent $Q \in R[\widetilde{C}]$ with $Q \equiv A_0 \pmod{\frakm}$. Because $[\widetilde{A}, \widetilde{C}] = 0$, $P$ and $Q$ commute, so $E := P(I_d - Q)$ is an idempotent lying in $\frakm M_d(R)$; hence $E = E^n \in \frakm^n M_d(R)$ for all $n \ge 1$, forcing $E = 0$ and symmetrically $(I_d - P)Q = 0$, i.e.\ $P = Q$. Since $P \in R[\widetilde{A}]$ commutes with $\widetilde{C}, \widetilde{D}$ and $P = Q \in R[\widetilde{C}]$ commutes with $\widetilde{A}, \widetilde{B}$, $P$ commutes with all four universal matrices.

Set $G := P A_0 + (I_d - P)(I_d - A_0) \in M_d(R)$. Then $G \equiv A_0^2 + (I_d - A_0)^2 = I_d \pmod{\frakm}$, so $G \in \GL_d(R)$, and $P G = P A_0 = G A_0$, giving $G^{-1} P G = A_0$. Conjugating $(\widetilde{A}, \widetilde{B}, \widetilde{C}, \widetilde{D})$ by $G$ simultaneously block-diagonalizes all four matrices with $3 \times 3$ top-left blocks $(\widetilde{A}_{11}, \widetilde{B}_{11}, \widetilde{C}_{11}, \widetilde{D}_{11}) \equiv (0,0,0,0) \pmod{\frakm}$ satisfying the cross-commutation equations of $X_3^{\frakgl}$. This defines a continuous local $k$-algebra homomorphism $\rho^* : \widehat{\calO}_{X_3^{\frakgl}, 0} \to R$. Conversely, the closed immersion $\iota : X_3^{\frakgl} \hookrightarrow X_d^{\frakgl}$, $(A',B',C',D') \mapsto (\operatorname{diag}(A', I_{d-3}), \operatorname{diag}(B',0), \operatorname{diag}(C', I_{d-3}), \operatorname{diag}(D',0))$, sends $0 \mapsto q$ and induces $\iota^* : R \to \widehat{\calO}_{X_3^{\frakgl}, 0}$ with $\iota^* \circ \rho^* = \id$ (under $\iota^*$, $P_n$ converges to $A_0$, hence $G \mapsto I_d$). Thus $\rho^*$ is injective. By Step~3 and graded injection $k[X_3^{\frakgl}] \hookrightarrow \widehat{\calO}_{X_3^{\frakgl}, 0}$, $\widehat{\calO}_{X_3^{\frakgl}, 0}$ is non-reduced; therefore $R = \widehat{\calO}_{X_d^{\frakgl}, q}$ is non-reduced. By excellence of the finitely generated $k$-algebra $k[X_d^{\frakgl}]$, $\calO_{X_d^{\frakgl}, q}$ and hence $k[X_d^{\frakgl}]$ are non-reduced. Since $p \nmid d$, $\frakgl_d = k I_d \oplus \fraksl_d$ splits centrally, giving $k[X_d^{\frakgl}] \cong k[X_d^{\fraksl}][t_1, t_2, t_3, t_4]$; therefore $B := k[X_d^{\fraksl}]$ contains a nonzero nilpotent element $g \neq 0$.

\emph{Step 5 (Scheme retraction to $\calC_G$ and transfer to $\calV_G$).}
Because $G$ is simple and $\tau_1 \neq \tau_2$ share $e_0$, we have $\tau_1 \cap \tau_2 = \{e_0\}$. For each $i \in \{1, 2\}$, the two outer edges of $\tau_i \setminus \{e_0\}$ have bond dimensions $\ge 2$, so $\dim_k \bigotimes_{e \in \tau_i \setminus \{e_0\}} \fraksl_{d_e} \ge 3 \cdot 3 = 9 \ge 2$. Pick two distinct outer basis indices $\mu_1, \mu_2$ for $\tau_1$ and $\nu_1, \nu_2$ for $\tau_2$, and define affine $k$-scheme morphisms
\[
X_d^{\fraksl} \;\xrightarrow{\;\iota_G\;}\; \calC_G \;\xrightarrow{\;\rho_G\;}\; X_d^{\fraksl},
\]
where $\iota_G(A, B, C, D)$ sets $A_{\tau_1, e_0; \mu_1} := A$, $A_{\tau_1, e_0; \mu_2} := B$, $A_{\tau_2, e_0; \nu_1} := C$, $A_{\tau_2, e_0; \nu_2} := D$, and all other coordinates of $W_\triangle$ to $0$, while $\rho_G$ projects onto those four slices. Since $\rho_G \circ \iota_G = \id_{X_d^{\fraksl}}$ scheme-theoretically, $\rho_G^* : B \hookrightarrow k[\calC_G]$ is injective. Because $X_d^{\fraksl}$ is defined by homogeneous quadratic equations, $B$ is $\Z_{\ge 0}$-graded and injects into its completion $\widehat{B} = \widehat{\calO}_{X_d^{\fraksl}, 0}$, yielding
\[
B \;\hookrightarrow\; \widehat{B} \;\hookrightarrow\; \widehat{\calO}_{\calC_G, 0} \;\hookrightarrow\; k[[U]] \mathbin{\widehat{\otimes}_k} \widehat{\calO}_{\calC_G, 0} \;\cong\; \widehat{\calO}_{\calV_G, P_G}.
\]
Thus $g \neq 0$ maps to a nonzero nilpotent in $\widehat{\calO}_{\calC_G, 0}$ and $\widehat{\calO}_{\calV_G, P_G}$, proving $\neg$(iii).
\end{proof}

\begin{remark}[Comparison with Ordinary Commuting Schemes and Normalized-Slice Equations]
Corollary~\ref{cor:non-reduced} highlights a striking contrast between \emph{cross-commuting} schemes and \emph{ordinary} commuting schemes $D_r(\fraksl_d)$: (1)~for ordinary commuting pairs $D_2$, Sempliner--Yang~\cite[Thm.~1.2]{SY26} claim normality and reducedness for connected reductive groups in characteristic $0$ and sufficiently large positive characteristics; (2)~for ordinary commuting quadruples $D_4$, Jelisiejew--\v{S}ivic~\cite[Thm.~B]{JS21} prove non-reducedness for $d \ge 8$ in characteristic $0$ (which already yields non-reducedness of $\calC_G$ whenever four triangles share an edge of bond dimension $d_{e_0} \ge 8$ in characteristic $0$ by retracting $D_4(\fraksl_{d_{e_0}}) \to \calC_G$); whereas (3)~allowing noncommuting pairs within each triangle sector causes non-reducedness of $\calC_G$ to occur \emph{immediately} at two triangles and bond dimension $d_{e_0} \ge 3$ in every characteristic $p \nmid d_{e_0}$, completely closing the reducedness classification for $\calV_G$ at $P_G$. Theorem~\ref{thm:normal-form} establishes the completed-ring isomorphism without claiming absence of cubic or higher syzygies among the quadratic generators of $J_{\mathrm{comm}}$ (such as $\Tr(X[X,Y]) = 0$).

Theorem~\ref{thm:normal-form} is also structurally distinct from the classical Strassen equations and the normalized-slice commuting-matrix constructions for abelian or minimal-border-rank tensors of Landsberg--Micha{\l}ek~\cite{LM17} and Jelisiejew--Landsberg--Pal~\cite{JLP23}. Those works pass to a single invertible slice of a $3$-tensor and obtain pairwise commutativity of \emph{all} remaining slices (giving abelian algebras inside $\operatorname{End}(V)$) as necessary conditions for low border rank. Here, by contrast, Theorem~\ref{thm:normal-form} gives an \emph{exact} scheme-theoretic local ideal presentation for simultaneous graph-indexed flattening-rank constraints around $P_G$: it enforces commutation only \emph{between distinct triangle sectors} sharing an edge $e \in \tau \cap \sigma$, while allowing arbitrary noncommuting slice algebras within any single triangle sector $\tau$.
\end{remark}

\subsection{Complete Proof of Theorem~\ref{thm:normal-form}}

\begin{proof}
We divide the proof into four steps, maintaining positive-characteristic ($p \nmid d_e$) and edge-orientation precision throughout.

\medskip\noindent\textbf{Step 1: Formal orbit slice without exponentials.}
Choose a linear complement $\mathfrak{u} \subseteq \frakgl_{\mathrm{loc}} = \bigoplus_{v \in T} \frakgl(V_v)$ to $\ker(d\alpha_I)$ ($\dim \mathfrak{u} = \dim \calO_G$), with formal coordinates $U = (U_v)_{v \in T} \in \mathfrak{u}$. Avoid exponentials in positive characteristic by defining the polynomial group-valued map
\[
g(U) \;:=\; \bigl(I_{V_v} + U_v\bigr)_{v \in T} \;\in\; \GL_{\mathrm{loc}}\bigl(k[[U]]\bigr),
\]
which is invertible over $k[[U]]$ with $g(0) = I$ and $d(g(U) \cdot P_G)_0 = d\alpha_I|_{\mathfrak{u}} : \mathfrak{u} \xrightarrow{\sim} T_{P_G}\calO_G$.

Fix a total ordering $\tau_1 < \tau_2 < \dots < \tau_r$ on $\triangle(G)$. For formal variables $A = (A_{\tau_1}, \dots, A_{\tau_r})$ on $W_\triangle$, define the \emph{oriented edgewise product} $P(A) \in \mathcal{H}_G \otimes_k k[[A]]$ by multiplying in the algebra $\bigotimes_{e \in E} \End(k^{d_e})$ (using the fixed orientation $s(e) \to t(e)$ on every edge):
\begin{equation}\label{eq:edgewise-prod}
P(A) \;:=\; \prod_{i=1}^{r} \bigl(P_G + A_{\tau_i}\bigr)
\;=\; P_G + \sum_{i=1}^r A_{\tau_i} + \sum_{1 \le i < j \le r} A_{\tau_i} \cdot A_{\tau_j} + \cdots.
\end{equation}
Let $W_{\mathrm{ob}} := \bigoplus_{S \text{ non-intersecting}} W_S$ be the canonical complement to $T_{P_G}\calV_G = T_{P_G}\calO_G \oplus W_\triangle$ in $\mathcal{H}_G$, with formal coordinates $Y \in W_{\mathrm{ob}}$. The formal map $(U, A, Y) \mapsto T(U, A, Y) := g(U) \cdot (P(A) + Y)$ has invertible differential $d\alpha_I(U) + A + Y$ at $(0, 0, 0)$, so by the formal inverse function theorem its pullback on completed local rings is an isomorphism
\[
\Psi : \widehat{\calO}_{\mathcal{H}_G, P_G} \;\xrightarrow{\;\sim\;}\; k[[U, A, Y]].
\]
Because the ideal $I_G$ of all $(r_B + 1)$-minors is $\GL_{\mathrm{loc}}$-invariant and $g(U) \in \GL_{\mathrm{loc}}(k[[U]])$ is invertible, $U$ drops out identically:
\[
\Psi(I_G) \;=\; I_{\mathrm{RT}} \cdot k[[U, A, Y]],
\]
where $I_{\mathrm{RT}} \subset k[[A, Y]]$ is generated by all $(r_B + 1)$-minors of $\Flat_B(P(A) + Y)$ over all $B \subseteq T$.

\medskip\noindent\textbf{Step 2: Formal elimination of the obstructed coordinates $Y$.}
For each bipartition $B \mid B^c$, write $\Flat_B(P(A) + Y) = \begin{psmallmatrix} M_{11} & M_{12} \\ M_{21} & M_{22} \end{psmallmatrix}$ in the orthogonal block splitting of Theorem~\ref{thm:infinitesimal}(b). At $(A, Y) = (0, 0)$, $M_{11}(0,0) = A_0 = \bigotimes_{e \in \delta_G(B)} I_e$ is invertible of size $r_B \times r_B$, so $M_{11}(A, Y)$ is invertible over $k[[A, Y]]$. By Gaussian elimination over the local ring $k[[A, Y]]$, the ideal of $(r_B + 1)$-minors of $\Flat_B(P(A) + Y)$ is generated identically by the entries of the Schur complement
\begin{equation}\label{eq:schur-comp}
S_B(A, Y) \;:=\; M_{22}(A, Y) \;-\; M_{21}(A, Y)\, M_{11}(A, Y)^{-1}\, M_{12}(A, Y).
\end{equation}
By Theorem~\ref{thm:infinitesimal}(b), the linearization of $(S_B(A, Y))_{B \subseteq T}$ at $(0,0)$ vanishes on $A$ and is \emph{injective} on $W_{\mathrm{ob}}$: for each non-intersecting $S \subseteq E$, selecting one bipartition $B_S$ separating two vertex-disjoint edges of $S$ and projecting $S_{B_S}(A, Y)$ onto the $W_S$-slot extracts an equation $Y_S + F_S(A, Y) = 0$ with $F_S \in (A, Y)^2$. The combined selected projection is an isomorphism on $W_{\mathrm{ob}}$, so by the formal implicit function theorem the system $\{Y_S + F_S(A, Y) = 0\}_{S \text{ non-intersecting}}$ admits a unique solution $Y = \Phi(A) \in \frakm_A^2\, W_{\mathrm{ob}}[[A]]$. Substituting $Y = \Phi(A)$ gives
\[
k[[A, Y]] / I_{\mathrm{RT}} \;\cong\; k[[A]] / I_{\mathrm{RT}}',
\]
where $I_{\mathrm{RT}}' \subset k[[A]]$ is generated by all entries of $S_B(A, \Phi(A))$ across all $B \subseteq T$. Note that $S_B(A, \Phi(A)) \equiv S_B(A, 0) + \Flat_B(\Phi(A))_{22} \pmod{\frakm_A^3}$ and $I_{\mathrm{RT}}' \subseteq \frakm_A^2$.

\medskip\noindent\textbf{Step 3: Oriented edgewise factorization over the non-reduced ring $R = k[[A]]/J$ ($I_{\mathrm{RT}}' \subseteq J$).}
Let $J := J_{\mathrm{comm}} \cdot k[[A]]$ and $R := k[[A]] / J$ (without assuming $R$ is reduced). We prove by an explicit index calculation over $R$ that $\Flat_B(P(A))$ factors through a free $R$-module of rank $r_B$ for every bipartition $B \mid B^c$, forcing every $(r_B + 1)$-minor of $\Flat_B(P(A))$ to vanish in $R$, hence $\Phi(A) \equiv 0 \pmod{J}$ and $I_{\mathrm{RT}}' \subseteq J$.

Fix a bipartition $B \mid B^c$. Every triangle $\tau \in \triangle(G)$ has three vertices, so it lies in one of $\{\tau \subseteq B\}$, $\triangle_L(B)$ (two vertices in $B$, one in $B^c$), $\{\tau \subseteq B^c\}$, or $\triangle_R(B)$ (one vertex in $B$, two in $B^c$). Set
\[
\triangle_B^{\mathrm{left}} := \{\tau \subseteq B\} \cup \triangle_L(B), \qquad
\triangle_B^{\mathrm{right}} := \{\tau \subseteq B^c\} \cup \triangle_R(B).
\]
Every $\tau \in \triangle_B^{\mathrm{left}}$ has all edges in $E(B) \cup \delta_G(B)$, while every $\sigma \in \triangle_B^{\mathrm{right}}$ has all edges in $E(B^c) \cup \delta_G(B)$. For any distinct $\tau \neq \sigma \in \triangle(G)$ and any $e \in \tau \cap \sigma$, the $R$-subalgebras $\mathcal{B}_{\tau, e}, \mathcal{B}_{\sigma, e} \subseteq \End(R^{d_e})$ generated by the slices $\{A_{\tau,e;\mu}\}$ and $\{A_{\sigma,e;\nu}\}$ commute elementwise in $\End(R^{d_e})$ by definition of $J$. Consequently, in $\bigotimes_{e \in E} \End(R^{d_e})$, all factors $(P_G + A_\tau)$ for $\tau \neq \sigma$ commute pairwise, so reordering~\eqref{eq:edgewise-prod} over $R$ yields
\begin{align*}
P(A) &\;=\; P_L(A) \cdot P_R(A) \quad\text{in }\bigotimes_{e \in E} \End(R^{d_e}), \\
P_L &\;:=\; \prod_{\tau \in \triangle_B^{\mathrm{left}}} (P_G + A_\tau),
\qquad
P_R \;:=\; \prod_{\sigma \in \triangle_B^{\mathrm{right}}} (P_G + A_\sigma).
\end{align*}

Now split the crossing edges $\delta_G(B) = \delta^+(B) \sqcup \delta^-(B)$, where $e \in \delta^+(B)$ has $s(e) \in B, t(e) \in B^c$, and $e \in \delta^-(B)$ has $s(e) \in B^c, t(e) \in B$. Write
\[
P_L(A) \;=\; \widehat{P}_L(A) \otimes I_{E(B^c)},
\qquad
P_R(A) \;=\; I_{E(B)} \otimes \widehat{P}_R(A),
\]
where $\mathcal{A}_{E(B)} := \bigotimes_{e \in E(B)} \End_R(R^{d_e})$, $\mathcal{A}_{E(B^c)} := \bigotimes_{e \in E(B^c)} \End_R(R^{d_e})$, $\widehat{P}_L(A) \in \mathcal{A}_{E(B)} \otimes_R \bigotimes_{e \in \delta_G(B)} \End_R(R^{d_e})$, and $\widehat{P}_R(A) \in \bigotimes_{e \in \delta_G(B)} \End_R(R^{d_e}) \otimes_R \mathcal{A}_{E(B^c)}$ (possible because every $\tau \in \triangle_B^{\mathrm{left}}$ is disjoint from $E(B^c)$ and every $\sigma \in \triangle_B^{\mathrm{right}}$ is disjoint from $E(B)$). Regrouping the tensor factors of $\widehat{P}_L(A) \otimes_R \widehat{P}_R(A)$ by edge puts an ordered pair slot $\End(R^{d_e}) \otimes_R \End(R^{d_e})$ at each crossing edge $e \in \delta_G(B)$. Define two $R$-linear local multiplication maps on slot $e$,
\[
m_e,\, m_e^{\mathrm{op}} : \End(R^{d_e}) \otimes_R \End(R^{d_e}) \longrightarrow \End(R^{d_e}),
\qquad
m_e(X \otimes Y) := XY, \quad m_e^{\mathrm{op}}(X \otimes Y) := YX,
\]
so that $P(A) = P_L(A) \cdot P_R(A) = \bigl(\id_{E(B)} \otimes \bigotimes_{e \in \delta_G(B)} m_e \otimes \id_{E(B^c)}\bigr)\bigl(\widehat{P}_L(A) \otimes_R \widehat{P}_R(A)\bigr)$.

We verify that for each single crossing edge $e_0 \in \delta_G(B)$, applying $(m_{e_0} - m_{e_0}^{\mathrm{op}})$ on slot $e_0$ while leaving all other tensor slots uncontracted annihilates $\widehat{P}_L(A) \otimes_R \widehat{P}_R(A)$ identically over the (possibly non-reduced) ring $R$. Indeed, fixing $e_0$ and expanding all remaining edge slots $e \neq e_0$ in the fixed standard matrix-unit basis $\{E_\mu^{(\neq e_0)}\}$ (a free $R$-basis over $R$) gives
\[
\widehat{P}_L(A) \;=\; \sum_{\mu} E_\mu^{(\neq e_0)} \otimes L_\mu^{(e_0)},
\qquad
\widehat{P}_R(A) \;=\; \sum_{\nu} E_\nu^{(\neq e_0)} \otimes R_\nu^{(e_0)},
\]
where each $e_0$-slice $L_\mu^{(e_0)} \in \End_R(R^{d_{e_0}})$ is a finite $R$-linear combination of finite products of slices from $\bigcup_{\tau \in \triangle_B^{\mathrm{left}}} \mathcal{B}_{\tau, e_0}$ (obtained by expanding each factor $P_G + A_\tau$ on its non-$e_0$ edges in the standard matrix-unit basis, with factors whose triangles omit $e_0$ contributing $R$-scalar multiples of $I_{d_{e_0}}$), and each $R_\nu^{(e_0)} \in \End_R(R^{d_{e_0}})$ is a finite $R$-linear combination of finite products of slices from $\bigcup_{\sigma \in \triangle_B^{\mathrm{right}}} \mathcal{B}_{\sigma, e_0}$. Because $\triangle_B^{\mathrm{left}} \cap \triangle_B^{\mathrm{right}} = \emptyset$, every generator of $L_\mu^{(e_0)}$ commutes in $\End(R^{d_{e_0}})$ with every generator of $R_\nu^{(e_0)}$ modulo $J$, so $L_\mu^{(e_0)} R_\nu^{(e_0)} = R_\nu^{(e_0)} L_\mu^{(e_0)}$ in $\End(R^{d_{e_0}})$ for every pair $(\mu, \nu)$. Hence
\begin{equation}\label{eq:edge-annihilate}
\bigl((m_{e_0} - m_{e_0}^{\mathrm{op}}) \otimes \id_{\text{other}}\bigr)\bigl(\widehat{P}_L(A) \otimes_R \widehat{P}_R(A)\bigr)
\;=\; \sum_{\mu,\nu} E_\mu^{(\neq e_0)} \otimes E_\nu^{(\neq e_0)} \otimes \bigl(L_\mu^{(e_0)} R_\nu^{(e_0)} - R_\nu^{(e_0)} L_\mu^{(e_0)}\bigr) \;=\; 0.
\end{equation}
Because the maps $m_e, m_e^{\mathrm{op}}$ for distinct crossing edges $e \in \delta_G(B)$ act on distinct tensor slots, they commute with one another. Applying~\eqref{eq:edge-annihilate} inductively to replace $m_e$ by $m_e^{\mathrm{op}}$ one reversed edge $e \in \delta^-(B)$ at a time (without ever assuming a simultaneous slice-adapted pure-tensor decomposition) yields
\[
P(A) \;=\; \Bigl(\id_{E(B)} \otimes \bigotimes_{e \in \delta^+(B)} m_e \otimes \bigotimes_{e \in \delta^-(B)} m_e^{\mathrm{op}} \otimes \id_{E(B^c)}\Bigr)\bigl(\widehat{P}_L(A) \otimes_R \widehat{P}_R(A)\bigr).
\]
Now define $\theta_{B,e} : \End(R^{d_e}) \to \End(R^{d_e})$ by $\theta_{B,e}(X) := X$ for $e \in \delta^+(B)$ and $\theta_{B,e}(X) := X^T$ for $e \in \delta^-(B)$, and let $\Theta_B$ apply $\theta_{B,e}$ on every crossing edge $e \in \delta_G(B)$ (and the identity on internal edges). For $e \in \delta^+(B)$, $\theta_{B,e} \circ m_e = m_e \circ (\theta_{B,e} \otimes \theta_{B,e})$ tautologically; for $e \in \delta^-(B)$, $(YX)^T = X^T Y^T$ gives the exact $R$-linear identity $\theta_{B,e} \circ m_e^{\mathrm{op}} = m_e \circ (\theta_{B,e} \otimes \theta_{B,e})$. Applying $\Theta_B$ therefore yields
\begin{equation}\label{eq:theta-comm}
\Theta_B\bigl(P(A)\bigr) \;=\; \Bigl(\id_{E(B)} \otimes \bigotimes_{e \in \delta_G(B)} m_e \otimes \id_{E(B^c)}\Bigr)\Bigl(\Theta_B\bigl(\widehat{P}_L(A)\bigr) \otimes_R \Theta_B\bigl(\widehat{P}_R(A)\bigr)\Bigr).
\end{equation}
Let $V_B := \bigotimes_{v \in B} V_v$, $V_{B^c} := \bigotimes_{v \in B^c} V_v$, and $\mathcal{H}_{\delta(B)} := \bigotimes_{e \in \delta_G(B)} R^{d_e}$ (a free $R$-module of rank $r_B$). Indexing basis elements of $V_B$ by $(\mathbf{i}_B, \mathbf{a})$ ($\mathbf{i}_B$ for $E(B)$, $\mathbf{a} = (a_e)_{e \in \delta_G(B)}$), basis elements of $V_{B^c}$ by $(\mathbf{j}_{B^c}, \mathbf{b})$, and basis elements of $\mathcal{H}_{\delta(B)}$ by $\mathbf{k} = (k_e)_{e \in \delta_G(B)}$, let $\widetilde{L}_B(A) \in R^{\dim V_B \times r_B}$ be the coordinate matrix of $\Theta_B(\widehat{P}_L(A))$ with entry $(\mathbf{i}_B, \mathbf{a}), \mathbf{k}$ equal to the entry at internal multi-index $\mathbf{i}_B$ and crossing-edge matrix positions $(a_e, k_e)_{e \in \delta_G(B)}$, and let $\widetilde{R}_{B^c}(A) \in R^{\dim V_{B^c} \times r_B}$ be the coordinate matrix of $\Theta_B(\widehat{P}_R(A))$ with entry $(\mathbf{j}_{B^c}, \mathbf{b}), \mathbf{k}$ equal to the entry at internal multi-index $\mathbf{j}_{B^c}$ and crossing-edge positions $(k_e, b_e)_{e \in \delta_G(B)}$. Because $\Flat_B(P(A))_{(\mathbf{i}_B,\mathbf{a}),\,(\mathbf{j}_{B^c},\mathbf{b})}$ is precisely the entry of $\Theta_B(P(A))$ at $(\mathbf{i}_B, \mathbf{j}_{B^c}, (a_e, b_e)_{e \in \delta_G(B)})$, equation~\eqref{eq:theta-comm} reads entrywise over $R$ as
\begin{align}
\Flat_B(P(A))_{(\mathbf{i}_B,\mathbf{a}),\,(\mathbf{j}_{B^c},\mathbf{b})}
&\;=\; \sum_{\mathbf{k}} \widetilde{L}_B(A)_{(\mathbf{i}_B,\mathbf{a}),\,\mathbf{k}}\, \widetilde{R}_{B^c}(A)_{(\mathbf{j}_{B^c},\mathbf{b}),\,\mathbf{k}} \nonumber\\
&\;=\; \bigl(\widetilde{L}_B(A)\, I_{r_B}\, \widetilde{R}_{B^c}(A)^T\bigr)_{(\mathbf{i}_B,\mathbf{a}),\,(\mathbf{j}_{B^c},\mathbf{b})}.\label{eq:flat-factor}
\end{align}
Thus $\Flat_B(P(A)) = \widetilde{L}_B(A)\, I_{r_B}\, \widetilde{R}_{B^c}(A)^T$ is a dimensionally valid $(\dim V_B \times r_B)(r_B \times r_B)(r_B \times \dim V_{B^c})$ factorization over the (possibly non-reduced) ring $R$. By Cauchy--Binet over the commutative ring $R$, every $(r_B + 1)$-minor of $\Flat_B(P(A))$ vanishes in $R$. Hence $S_B(A, 0) \equiv 0 \pmod{J}$ for every $B \subseteq T$. By uniqueness of the formal implicit solution in Step~2, $\Phi(A) \equiv 0 \pmod{J}$, so $S_B(A, \Phi(A)) \equiv 0 \pmod{J}$ for all $B \subseteq T$, proving $I_{\mathrm{RT}}' \subseteq J$.

\medskip\noindent\textbf{Step 4: Orientation-invariant degree-$2$ commutator extraction and Nakayama's lemma ($J \subseteq I_{\mathrm{RT}}'$).}
Fix two distinct triangles $\tau_1 < \tau_2$ sharing an edge $e = \{x, y\} \in \tau_1 \cap \tau_2$, with third vertices $p \in \tau_1$ and $q \in \tau_2$ ($p \neq q$). Let $S := \tau_1 \triangle \tau_2 = \{xp, yp, xq, yq\}$ and $S^+ := \tau_1 \cup \tau_2 = \{xy, xp, yp, xq, yq\}$.

Choose two bipartitions $B_1, B_2$ of $T$ that split $\{x, y\}$ across the cut ($e \in \delta_G(B)$) and place $p, q$ on opposite sides:
$B_1$ restricts to $\{x, p\} \mid \{y, q\}$, and $B_2$ restricts to $\{x, q\} \mid \{y, p\}$ (using the same extension on $T \setminus \{x, y, p, q\}$).
For either cut $B \in \{B_1, B_2\}$, project the degree-$2$ part of
$S_B(A, \Phi(A)) \equiv M_{22}(A, \Phi(A)) - M_{21}(A, 0) A_0^{-1} M_{12}(A, 0) \pmod{\frakm_A^3}$
onto the $5$-edge grading piece $W_{S^+} = \fraksl_{d_e} \otimes \bigotimes_{f \in S} \fraksl_{d_f}$.
Observe that in the degree-$2$ expansion of $P(A) = \prod_i (P_G + A_{\tau_i})$ and $M_{21}^{(1)}(A) A_0^{-1} M_{12}^{(1)}(A)$:
\begin{itemize}
\item any pair of edge-disjoint triangles $\sigma_1, \sigma_2$ has six distinct traceless edge factors and therefore lies strictly in the $6$-edge sector $W_{\sigma_1 \cup \sigma_2}$, contributing zero to $W_{S^+}$;
\item any pair of triangles $\sigma_1, \sigma_2$ sharing an edge has union of $5$ edges with degree profile $(3,3,2,2)$ on $4$ vertices; in $S^+$ the edge $\{p,q\}$ does not lie in $S^+$ (even if $\{p,q\} \in E(G)$, as on $K_4$), so $\{\tau_1, \tau_2\}$ is the \emph{unique} pair of triangles in $G$ with $\sigma_1 \cup \sigma_2 = S^+$.
\end{itemize}
Projecting onto $W_{S^+}$, the quadratic term satisfies
\[
\operatorname{proj}_{W_{S^+}}\!\bigl(M_{22}^{(2)}(A, \Phi(A))\bigr) \;=\; \operatorname{proj}_{W_{S^+}}\!\bigl(\Flat_B(A_{\tau_1}\cdot A_{\tau_2} + \Phi^{(2)}(A))_{22}\bigr),
\]
where the product $A_{\tau_1}\cdot A_{\tau_2}$ places $\theta_{B,e}(A_{\tau_1, e} A_{\tau_2, e})$ on edge $e$ (since $\tau_1 < \tau_2$). Meanwhile, in $M_{21}^{(1)}(A) A_0^{-1} M_{12}^{(1)}(A)$, one of $\{\tau_1, \tau_2\}$ lies in $\triangle_L(B)$ (contributing to $M_{21}^{(1)}$) and the other lies in $\triangle_R(B)$ (contributing to $M_{12}^{(1)}$), placing $\theta_{B,e}(A_{\tau_L, e})\, \theta_{B,e}(A_{\tau_R, e})$ on edge $e$. Comparing the two on both orientations $e \in \delta^\pm(B)$:
\begin{itemize}
\item if $(\tau_1 \in \triangle_L(B),\, e \in \delta^+(B))$ or $(\tau_1 \in \triangle_R(B),\, e \in \delta^-(B))$, then $\theta_{B,e}(A_{\tau_1,e} A_{\tau_2,e}) - \theta_{B,e}(A_{\tau_L,e})\theta_{B,e}(A_{\tau_R,e}) = 0$;
\item if $(\tau_1 \in \triangle_R(B),\, e \in \delta^+(B))$ or $(\tau_1 \in \triangle_L(B),\, e \in \delta^-(B))$, then the difference equals $\pm \theta_{B,e}\bigl([A_{\tau_1, e}, A_{\tau_2, e}]\bigr)$.
\end{itemize}
This condition is invariant under $B \leftrightarrow B^c$ and flips between $B_1$ and $B_2$ (which swaps $\triangle_L \leftrightarrow \triangle_R$ while preserving $\delta^\pm$). Projecting $S_{B_1}(A, \Phi(A)) \equiv 0$ and $S_{B_2}(A, \Phi(A)) \equiv 0$ onto $W_{S^+}$ therefore gives, modulo $I_{\mathrm{RT}}' + \frakm_A^3$,
\[
\Phi^{(2)}(A)_{S^+} \;\equiv\; 0,
\qquad
\Phi^{(2)}(A)_{S^+} \pm \sum_{\mu,\nu} [A_{\tau_1, e; \mu}, A_{\tau_2, e; \nu}] \otimes E_\mu^{(\tau_1 \setminus e)} \otimes E_\nu^{(\tau_2 \setminus e)} \;\equiv\; 0.
\]
Subtracting eliminates $\Phi^{(2)}(A)_{S^+}$ and puts every entry of $[A_{\tau_1, e; \mu}, A_{\tau_2, e; \nu}]$ into $I_{\mathrm{RT}}' + \frakm_A^3$.

Since $I_{\mathrm{RT}}' \subseteq J$ and $J$ is generated in homogeneous degree $2$, every element $f \in J \cap \frakm_A^3$ lies in $\frakm_A J$ (expanding $f = \sum_a h_a g_a$ in homogeneous quadratic generators $g_a$, the degree-$2$ part $\sum_a h_a(0) g_a$ vanishes, leaving $f = \sum_a (h_a - h_a(0)) g_a \in \frakm_A J$). Hence every generator of $J$ lies in $I_{\mathrm{RT}}' + (J \cap \frakm_A^3) \subseteq I_{\mathrm{RT}}' + \frakm_A J$, giving $J = I_{\mathrm{RT}}' + \frakm_A J$. Because $k[[A]]$ is a Noetherian local ring and $J$ is finitely generated, Nakayama's lemma implies $I_{\mathrm{RT}}' = J$. Combining with Steps~1--2 yields~\eqref{eq:normal-form}.
\end{proof}

\begin{remark}[\'Etale-Local Normal Form]\label{rem:etale-local}
The polynomial coordinate map $\varphi : \mathfrak{u} \times W_\triangle \times W_{\mathrm{ob}} \to \mathcal{H}_G$, $(U, A, Y) \mapsto g(U) \cdot (P(A) + Y)$, from Step~1 already yields an \emph{\'etale-local} scheme-theoretic normal form rather than merely an abstract isomorphism of completed local rings. Indeed, $d\varphi_{(0,0,0)}$ is an isomorphism, so $\varphi$ is \'etale on a Zariski open neighborhood $\mathcal{U}$ of $(0,0,0)$. Let $R_{\mathrm{loc}} := \calO_{\mathfrak{u} \times W_\triangle \times W_{\mathrm{ob}}, (0,0,0)}$ and $\mathfrak{b} := (Y, J_{\mathrm{comm}}) R_{\mathrm{loc}}$. By Step~3 applied over the polynomial quotient $k[U, A]/J_{\mathrm{comm}}$, every $(r_B + 1)$-minor of $\Flat_B(g(U)\cdot P(A))$ vanishes modulo $J_{\mathrm{comm}}$, so $\varphi^*(I_G) R_{\mathrm{loc}} \subseteq \mathfrak{b}$. After $\frakm$-adic completion $\widehat{R}_{\mathrm{loc}} = k[[U, A, Y]]$, Steps~1--4 show $\Phi(A) \equiv 0 \pmod{J}$ and hence $\varphi^*(I_G) \widehat{R}_{\mathrm{loc}} = (Y - \Phi(A), J) \widehat{R}_{\mathrm{loc}} = \mathfrak{b} \widehat{R}_{\mathrm{loc}}$. Since $R_{\mathrm{loc}} \to \widehat{R}_{\mathrm{loc}}$ is faithfully flat, $(\mathfrak{b} / \varphi^*(I_G) R_{\mathrm{loc}}) \otimes_{R_{\mathrm{loc}}} \widehat{R}_{\mathrm{loc}} = 0$ forces $\varphi^*(I_G) R_{\mathrm{loc}} = \mathfrak{b}$. By finite presentation, shrinking $\mathcal{U}$ around $(0,0,0)$ gives an \'etale morphism $\varphi|_{\mathcal{U} \cap (\mathfrak{u} \times \calC_G \times \{0\})} : \mathcal{U} \cap (\mathfrak{u} \times \calC_G) \to \calV_G$ sending $(0, 0)$ to $P_G$.
\end{remark}

\section{Cross-Commuting Subspace Extremality and Book-Graph Onset (Theorem~D)}
\label{sec:book}

We now apply Theorem~\ref{thm:normal-form} to the \emph{$m$-page book graph} $B_m$ ($m \ge 1$): two spine vertices $\{0, 1\}$ joined by a shared edge $e_0 = \{0,1\}$ of bond dimension $d \ge 2$, together with $m$ apex vertices $2, \dots, m+1$ joined to $0$ and $1$ by outer edges of qubit bond dimension $2$ (a convenient parameter choice giving $9$ slices per page). Assuming $\mathrm{char}\,k = 0$ or $p \nmid 2d$, $\calC_{B_m}(d) \subset (\fraksl_d^9)^m$ is the scheme of $m$-tuples of $9$-tuples $(A^{(1)}, \dots, A^{(m)})$ obeying
\begin{equation}\label{eq:book-comm}
\bigl[A^{(i)}_\mu,\, A^{(j)}_\nu\bigr] \;=\; 0 \qquad (\forall\, 1 \le i \neq j \le m,\;\; 1 \le \mu, \nu \le 9).
\end{equation}

\subsection{Fixed-Subspace Cross-Commuting Extremality and Book-Graph Families}

Extending Schur's classical bound for abelian algebras~\cite{Sch05,Jac44} and Cl\'ement de Seguins Pazzis's $m = 2$ bound $\dim A + \dim B \le (n-1)^2 + 3$ for commuting matrix subspaces containing non-scalars~\cite{dSP09} (note: the author later withdrew~\cite{dSP09} citing a shorter proof, and we cite it strictly as priority lineage), consider the maximum total dimension of $m$ cross-commuting subspaces of $\fraksl_d$ (without assuming individual $U_i$ are abelian):
\[
F_m(d) \;:=\; \max\Bigl\{\sum_{i=1}^m \dim U_i \;:\; U_1, \dots, U_m \subseteq \fraksl_d,\;\; [U_i, U_j] = 0 \;\;\forall\, i \neq j\Bigr\}.
\]

\begin{theorem}[Fixed-Subspace Cross-Commuting Extrema and $m \le 4$ Book-Graph Onset]\label{thm:book}
Let $k$ be an algebraically closed field with $\mathrm{char}\,k = 0$ or $p \nmid 2d$, and let $d \ge 2$.
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item \emph{(Exact Fixed-Subspace Extrema for $m = 3$ and all $m \ge 4$.)} For every $d \ge 2$,
\begin{align*}
F_3(d) &\;=\; d^2 - 1 && (\text{attained by } U_1 = \fraksl_d,\, U_2 = U_3 = 0), \\
F_m(d) &\;=\; m\Bigl\lfloor \frac{d^2}{4}\Bigr\rfloor \quad (\forall\, m \ge 4) && (\text{attained by } U_1 = \dots = U_m = \mathcal{A}_{\mathrm{Schur}}),
\end{align*}
where $\mathcal{A}_{\mathrm{Schur}} := \bigl\{\begin{psmallmatrix} 0 & B \\ 0 & 0 \end{psmallmatrix} : B \in M_{\lfloor d/2\rfloor \times \lceil d/2\rceil}(k)\bigr\} \subset \fraksl_d$ is the Schur square-zero self-centralizing abelian subalgebra of dimension $\lfloor d^2/4\rfloor$.
\item \emph{(Book-Graph Family Comparison and $m \le 4$ Upper Bound on Collective Onset.)}
In $\calC_{B_m}(d) \subset (\fraksl_d^9)^m$:
\begin{itemize}
\item Each of the $m$ single-page irreducible components ($A^{(j)} = 0$ for $j \neq i_0$) has dimension $9(d^2 - 1)$.
\item For $d = 2$, $\calC_{B_1}(2) = \fraksl_2^9$ has dimension $27$; for every $m \ge 2$, identifying $\fraksl_2 \cong k^3$ renders $\calC_{B_m}(2)$ isomorphic to the generalized binomial edge scheme of the complete $m$-partite graph $K_{9,\dots,9}$ of Rauh~\cite[Cor.~4, Thm.~7]{Rau13} and Shen--Zhu~\cite[Prop.~3.5]{SZ23}, yielding $\dim \calC_{B_m}(2) = \max(27, 9m + 2)$ with exact collective onset at $m = 2 \to 3$ ($20 < 27 < 29$).
\item For every $d \ge 3$, the closed irreducible Schur square-zero commuting family~\cite{Gur92,LNS21,JS21} (parameterized by $W \in \Gr(\lfloor d/2\rfloor, d)$ together with $9m$ traceless maps $k^d/W \to W$; one $\GL_d$-conjugacy family for even $d$, two non-conjugate families via $\Gr(k_0, 2k_0+1)$ and $\Gr(k_0+1, 2k_0+1)$ for odd $d = 2k_0+1$, with birational incidence projection onto its image $\mathcal{S}_{k_0} \subset \calC_{B_m}(d)$) has exact dimension
\begin{equation}\label{eq:schur-dim}
D_{\mathrm{Schur}}(d, m) \;=\; (9m + 1)\Bigl\lfloor \frac{d^2}{4}\Bigr\rfloor
\end{equation}
(matching the nilpotent commuting-tuple dimension in~\cite[Thm.~4.8, Cor.~4.10]{LNS21} under their characteristic and large-tuple hypotheses; our incidence proof below establishes $\dim \mathcal{S}_{k_0} = (9m+1)\lfloor d^2/4\rfloor$ directly for all $d \ge 3$ and $p \nmid 2d$, independently of whether $\mathcal{S}_{k_0}$ is the largest family, as seen at $d = 3, m = 4$ where $D_{\mathrm{Cartan}} = 78 > 74$). Comparing against the single-page component shows that for all $d \ge 3$, $D_{\mathrm{Schur}}(d, m)$ strictly overtakes $9(d^2 - 1)$ at $m = 4$:
\begin{equation}\label{eq:schur-overtake}
28\Bigl\lfloor \frac{d^2}{4}\Bigr\rfloor \;<\; 9(d^2 - 1) \;<\; 37\Bigl\lfloor \frac{d^2}{4}\Bigr\rfloor \qquad (\forall\, d \ge 3).
\end{equation}
Moreover, at $d = 3$ the diagonal Cartan family $D_{\mathrm{Cartan}}(d, m) = (d-1)(9m + d)$ satisfies $D_{\mathrm{Cartan}}(3, 4) = 78 > D_{\mathrm{Schur}}(3, 4) = 74 > 72$, whereas for all $d \ge 4$ and $m \ge 1$, $D_{\mathrm{Schur}}(d, m) > D_{\mathrm{Cartan}}(d, m)$. Consequently, collective multi-page dominance in $\calC_{B_m}(d)$ begins at $m \le 4$ for every $d \ge 3$ (and at $m = 3$ for $d = 2$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_book_schur_transition.pdf}
\caption{Book-graph commuting-slice families and the $m \le 4$ Schur overtake (Theorem~\ref{thm:book}). (a)~Dimensions of the four competing families in $\calC_{B_m}(4)$ versus page count $m$: single-page ($135$), Schur square-zero ($4(9m+1)$), Levi-center ($m \ge 2$, $9(d-1)^2+9(m-1)+2(d-1)$), and Cartan ($3(9m+4)$), showing the Schur overtake at $m = 4$ ($148 > 135 > 112$). (b)~Normalized dimensions $D_{\mathrm{family}} / 9(d^2-1)$ across $d = 3, \dots, 12$ (with the $d = 2, m = 3$ collinear value $29/27$ plotted standalone): Schur at $m = 4$ lies strictly above $1$ for all $d \ge 3$ (approaching $37/36$), while at $d = 3$ Cartan ($78/72$) exceeds Schur ($74/72$); for $d \ge 3$, Schur at $m = 3$ and Levi-center at $m = 3$ stay strictly below $1$, and Cartan at $m = 4$ tends to $1/9$.}
\label{fig:book}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:book} via Diagonal-Torus Degeneration}

\begin{proof}
\emph{(a)} We degenerate $(U_1, \dots, U_m)$ to a torus-fixed tuple of coordinate subspaces in $\fraksl_d(k)$ (a standard Grassmannian degeneration technique in commuting matrix-space geometry; cf.~\cite{Gur92,LNS21,ORS22}). Choose the one-parameter subgroup $\lambda(t) = \operatorname{diag}(t^{w_1}, \dots, t^{w_d})$ of the diagonal torus $T \subset \GL_d$ with explicit exponents $w_a := 3^{d - a}$ ($1 \le a \le d$), so that all pairwise differences $w_a - w_b$ ($a \neq b$) are pairwise distinct nonzero integers. Under conjugation by $\lambda(t)$, every root space $k E_{ab}$ ($a \neq b$) is a distinct $1$-dimensional nonzero $\lambda$-weight space while the diagonal Cartan subalgebra $\mathfrak{h}$ is the $0$-weight space; hence the limit subspaces $V_i := \lim_{t \to 0} \lambda(t) U_i \lambda(t)^{-1}$ in $\Gr(\dim U_i, \fraksl_d)$ are automatically $T$-invariant. Because $[U_i, U_j] = 0$ is closed and $\GL_d$-invariant, $[V_i, V_j] = 0$ for all $i \neq j$, $\dim V_i = \dim U_i$, and each $V_i \subseteq \fraksl_d$ splits into off-diagonal root spaces $k E_{ab}$ ($a \neq b$), forming a directed edge set $E_i \subseteq \{(a,b) : a \neq b\}$ on $[d] := \{1, \dots, d\}$, plus a diagonal subspace $D_i := V_i \cap \mathfrak{h} \subseteq \mathfrak{h}$ ($\dim \mathfrak{h} = d - 1$). Write $r_i := \dim D_i$ and $e_i := |E_i|$, so $\sum_{i=1}^m \dim U_i = \sum_{i=1}^m (r_i + e_i)$.

Commutation $[V_i, V_j] = 0$ ($i \neq j$) imposes two exact combinatorial constraints:
\begin{enumerate}\renewcommand{\labelenumi}{(C\arabic{enumi})}
\item \emph{(No cross-color directed $2$-paths.)} If $(a,b) \in E_i$ and $(b,c) \in E_j$ ($i \neq j$), then $[E_{ab}, E_{bc}]$ equals $E_{ac}$ ($a \neq c$) or $E_{aa} - E_{bb}$ ($a = c$), both nonzero. Hence for every $b \in [d]$ and distinct colors $i \neq j$,
\begin{equation}\label{eq:no-2path}
\text{either } \deg_i^{\mathrm{in}}(b) = 0 \text{ or } \deg_j^{\mathrm{out}}(b) = 0.
\end{equation}
\item \emph{(Diagonal-edge orthogonality.)} For $(a,b) \in E_i$ and $H = \operatorname{diag}(h_1,\dots,h_d) \in D_j$ ($j \neq i$), $[H, E_{ab}] = (h_a - h_b) E_{ab} = 0$ forces $h_a = h_b$. Thus every $H \in D_j$ is constant on each connected component $C_1, \dots, C_{c_{\neq j}}$ of the undirected graph underlying $G_{\neq j} := \bigcup_{i \neq j} E_i$ on $[d]$. Because $p \nmid d = \sum_{r=1}^{c_{\neq j}} |C_r|$, at least one component has $|C_r| \not\equiv 0 \pmod{p}$, so the zero-trace equation $\sum_r |C_r| h_{C_r} = 0$ imposes a nontrivial linear constraint and yields
\begin{equation}\label{eq:diag-bound}
r_j \;=\; \dim D_j \;\le\; c_{\neq j} - 1.
\end{equation}
\end{enumerate}

We now bound the purely combinatorial integer quantity $\Sigma(E_1,\dots,E_m) := \sum_{j=1}^m (c_{\neq j} - 1 + e_j)$ for $m \in \{3, 4\}$ by induction on $d \ge 1$ (independent of characteristic; for $d = 1$, $\Sigma = 0$; for $d = 2$, $\Sigma \le 3$ for $m = 3$ and $\Sigma \le 4$ for $m = 4$ directly).
For each vertex $v \in [d]$, let $I(v) := \{i : \deg_i^{\mathrm{in}}(v) > 0\}$ and $O(v) := \{i : \deg_i^{\mathrm{out}}(v) > 0\}$. By~\eqref{eq:no-2path}, every pair $i \in I(v), j \in O(v)$ satisfies $i = j$, partitioning $[d]$ into pure sinks $S$ ($O = \emptyset, I \neq \emptyset$), pure sources $P$ ($I = \emptyset, O \neq \emptyset$), monochromatic transit sets $M_i$ ($I = O = \{i\}$), and isolated vertices $Z$ ($I = O = \emptyset$). Write $s := |S|, p := |P|, m_i := |M_i|, z := |Z|$. Every edge $(u,v) \in E_i$ has $u \in P \cup M_i$ and $v \in S \cup M_i$ ($u \neq v$), giving
\begin{equation}\label{eq:edge-cap}
e_i \;\le\; p s + m_i(p + s) + m_i(m_i - 1) \qquad (1 \le i \le m).
\end{equation}

\smallskip\noindent\emph{Reduction to connected $G_{\mathrm{all}} := \bigcup_{i=1}^m E_i$.}
If $G_{\mathrm{all}}$ is disconnected, partition $[d] = V_1 \sqcup V_2$ with $|V_1| = d_1 \ge 1$, $|V_2| = d_2 \ge 1$ ($d_1 + d_2 = d$). Since $c_{\neq j}(G) - 1 = (c_{\neq j}(G|_{V_1}) - 1) + (c_{\neq j}(G|_{V_2}) - 1) + 1$, induction gives:
\begin{itemize}
\item For $m = 3$: $\Sigma \le (d_1^2 - 1) + (d_2^2 - 1) + 3 = d_1^2 + d_2^2 + 1 \le (d_1 + d_2)^2 - 1 = d^2 - 1$, since $2 d_1 d_2 \ge 2$.
\item For $m = 4$: $\Sigma \le 4\lfloor d_1^2/4\rfloor + 4\lfloor d_2^2/4\rfloor + 4$. If $\min(d_1, d_2) = 1$, this equals $4\lfloor (d-1)^2/4\rfloor + 4 \le 4\lfloor d^2/4\rfloor$ (checked at $d = 2, 3$ and for $d \ge 4$ via $\lfloor d^2/4\rfloor - \lfloor (d-1)^2/4\rfloor = \lfloor d/2\rfloor \ge 2$). If $d_1, d_2 \ge 2$, then $d_1^2 + d_2^2 + 4 \le d^2 - 2 d_1 d_2 + 4 \le d^2 - 4 < 4\lfloor d^2/4\rfloor$.
\end{itemize}
Thus it suffices to assume $G_{\mathrm{all}}$ is connected on $[d]$ ($d \ge 2$, $z = 0$).

\smallskip\noindent\emph{Case 1: Only one color has edges} (say $e_1 > 0$, $e_2 = \dots = e_m = 0$). Then $c_{\neq 1} - 1 = d - 1$, while $G_{\neq j} = E_1$ is connected on $[d]$ for $j \ge 2$, forcing $c_{\neq j} - 1 = 0$. Hence $\Sigma = (d - 1) + e_1 \le (d - 1) + d(d - 1) = d^2 - 1 \le 4\lfloor d^2/4\rfloor$.

\smallskip\noindent\emph{Case 2: At least two colors have edges.}
If any vertex $v \in P$ (or $S$) is incident only to edges of a single color $j$, reclassify $v$ into $M_j$: this leaves $e_i$ ($i \neq j$) and $c_{\neq j}$ unchanged, keeps $v$ non-isolated in $G_{\neq i}$ ($i \neq j$), and preserves~\eqref{eq:edge-cap} for color $j$ (replacing $(p, m_j) \mapsto (p-1, m_j+1)$ increases $ps + m_j(p+s) + m_j(m_j-1)$ by $p - 1 + m_j \ge 0$). Now every vertex in $P \cup S$ touches at least two colors and is non-isolated in $G_{\neq j}$ for every $j$.
Set $n := \sum_{i=1}^m m_i = d - p - s$. For each $j$, let $K_1, \dots, K_{c_0}$ ($c_0 = c_0(G_{\neq j})$) be the connected components of $G_{\neq j}$ on $[d] \setminus M_j$, with $a_t := |K_t \cap P|$, $b_t := |K_t \cap S|$, and $\mu_{i,t} := |K_t \cap M_i|$ ($\mu_t := \sum_{i \neq j} \mu_{i,t}$). Then $c_{\neq j} = m_j + c_0(G_{\neq j})$, and every component $K_t$ contains at least one edge of $G_{\neq j}$ and meets $P \cup S$ (otherwise $K_t \subseteq M_i$ for a single $i \neq j$ would disconnect $G_{\mathrm{all}}$), so $a_t + b_t \ge 1$ and either $(a_t \ge 1, b_t \ge 1)$ or $(a_t + b_t \ge 1, \mu_t \ge 1)$.

Since no edge of $E_i$ ($i \neq j$) crosses between distinct components $K_t \neq K_{t'}$, subtracting missing cross-component pairs from the $c_0 = 1$ edge cap gives
\[
\sum_{i \neq j} e_i \;\le\; (m-1)ps + (p+s)(n - m_j) + \sum_{i \neq j} m_i(m_i - 1) - \sum_{1 \le t < t' \le c_0} \Delta(K_t, K_{t'}),
\]
where $\Delta(K_t, K_{t'}) := (m-1)(a_t b_{t'} + a_{t'} b_t) + (a_t + b_t)\mu_{t'} + (a_{t'} + b_{t'})\mu_t + 2\sum_{i \neq j} \mu_{i,t}\mu_{i,t'}$.
Unconditionally $\Delta(K_t, K_{t'}) \ge 2$, and when $n = 0$ (so $\mu_t = 0$ and every $K_t$ has $a_t, b_t \ge 1$), $\Delta(K_t, K_{t'}) \ge 2(m-1)$. Summing over $j = 1, \dots, m$, dividing by $m - 1$, and adding $\sum_{j=1}^m (c_{\neq j} - 1) = n + \sum_{j=1}^m (c_0(G_{\neq j}) - 1)$ yields
\begin{equation}\label{eq:master-ineq}
\Sigma \;\le\; m p s + (p + s)n + \sum_{i=1}^m m_i^2 + \sum_{j=1}^m \Bigl(c_0(G_{\neq j}) - 1 - \frac{\Delta_{\min}}{m-1}\binom{c_0(G_{\neq j})}{2}\Bigr),
\end{equation}
where $\Delta_{\min} = 2(m-1)$ if $n = 0$ and $\Delta_{\min} = 2$ if $n \ge 1$. For every integer $c \ge 1$, $c - 1 - 2\binom{c}{2} = -(c-1)^2 \le 0$, $c - 1 - \binom{c}{2} = -\frac{1}{2}(c-1)(c-2) \le 0$, and $c - 1 - \frac{2}{3}\binom{c}{2} = \frac{1}{3}(c-1)(3-c) \le \frac{1}{3}$. Checking the three subcases:
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item \emph{$n = 0$:} $p, s \ge 1$, $p + s = d$, and the last sum in~\eqref{eq:master-ineq} is $\le 0$, giving $\Sigma \le m p s$, which is $\le d^2 - 1$ for $m = 3$ and $\le 4\lfloor d^2/4\rfloor$ for $m = 4$.
\item \emph{$n \ge 1$ and $p, s \ge 1$:} Set $N := m p s + (p+s)n + \sum_{i=1}^m m_i^2 \in \Z$, so $\sum m_i^2 \le n^2$ gives $N \le m p s + (p+s)n + n^2$. For $m = 3$, the last sum in~\eqref{eq:master-ineq} is $\le 0$, giving $\Sigma \le N \le 3ps + (p+s)n + n^2 = d^2 - (p-s)^2 - ps - (p+s)n \le d^2 - 1$. For $m = 4$, each of the four summands in the last sum of~\eqref{eq:master-ineq} is $\le \frac{1}{3}$, so $\Sigma \le N + \frac{4}{3}$; since both $\Sigma$ and $N$ are integers, this forces $\Sigma \le N + 1 \le 4ps + (p+s)n + n^2 + 1 = d^2 - (p-s)^2 - (p+s)n + 1 \le d^2 - 1 \le 4\lfloor d^2/4\rfloor$.
\item \emph{$p = 0$ or $s = 0$:} By symmetry assume $s = 0$ ($p \ge 1, p + n = d$). Since at least two colors have edges and each requires $m_i \ge 1$, at least two $m_i$ are $\ge 1$, so $n \ge 2$ ($d \ge 3$) and $\sum m_i^2 \le (n-1)^2 + 1 = n^2 - 2n + 2$. Again $\Sigma \le N + \frac{4}{3}$ with $\Sigma, N \in \Z$ forces $\Sigma \le N + 1$, giving
\begin{align*}
\Sigma
&\;\le\; p n + (n^2 - 2n + 2) + 1 \;=\; n(d - 2) + 3 \\
&\;\le\; (d - 1)(d - 2) + 3 \;=\; d^2 - 3d + 5 \;\le\; d^2 - 1 \;\le\; 4\Bigl\lfloor\frac{d^2}{4}\Bigr\rfloor \qquad (d \ge 3).
\end{align*}
\end{enumerate}
This proves $F_3(d) \le d^2 - 1$ and $F_4(d) \le 4\lfloor d^2/4\rfloor$. For any $m \ge 4$ and cross-commuting $(U_1, \dots, U_m)$, summing $\sum_{j \in S} \dim U_j \le F_4(d) = 4\lfloor d^2/4\rfloor$ over all $\binom{m}{4}$ four-element subsets $S \subset \{1, \dots, m\}$ counts each $\dim U_i$ exactly $\binom{m-1}{3}$ times, yielding $\sum_{i=1}^m \dim U_i \le \frac{4\binom{m}{4}}{\binom{m-1}{3}}\lfloor d^2/4\rfloor = m\lfloor d^2/4\rfloor$. Matching lower bounds are attained by $U_1 = \fraksl_d, U_2 = U_3 = 0$ and $U_1 = \dots = U_m = \mathcal{A}_{\mathrm{Schur}}$.

\medskip\noindent\emph{(b)}
On $B_m$, each single-page locus ($A^{(j)} = 0$ for $j \neq i_0$) is $\fraksl_d^9$ of dimension $9(d^2 - 1)$, and is an irreducible component because two generic elements of $\fraksl_d$ have trivial centralizer in $\fraksl_d$, forcing $A^{(j)} = 0$ ($j \neq i_0$) on a nonempty Zariski-open subset.

For $d = 2$ ($\mathrm{char}\,k \neq 2$), writing $X = \begin{psmallmatrix} z & x \\ y & -z \end{psmallmatrix} \in \fraksl_2$, the entries of $[X, Y]$ generate the $2 \times 2$ minors of the two coordinate columns $(x, y, z)^T \in k^3$, identifying $\calC_{B_m}(2)$ directly with the generalized binomial edge scheme of the complete $m$-partite graph $K_{9,\dots,9}$ with $3$ rows~\cite{Rau13,SZ23} (for ordinary generalized binomial edge ideals, Conca--De Negri--Welker~\cite[Thm.~5.1]{CDNW25} prove the stronger Cartwright--Sturmfels property); by Shen--Zhu~\cite[Prop.~3.5]{SZ23}, $\dim \calC_{B_m}(2) = \max(9m + 2, 27)$ (exact transition $m = 2 \to 3$: $20 < 27 < 29$).

For $d \ge 3$, let $k_0 := \lfloor d/2 \rfloor$ and consider the classical Schur square-zero incidence bundle~\cite{Gur92,LNS21,JS21}
\[
\mathcal{I}_{k_0} \;:=\; \Bigl\{\bigl(W, (A^{(i)}_\mu)\bigr) \in \Gr(k_0, d) \times (\fraksl_d^9)^m \;:\; \im(A^{(i)}_\mu) \subseteq W \subseteq \ker(A^{(i)}_\mu) \;\;\forall\, i, \mu\Bigr\}.
\]
Every point of $\mathcal{I}_{k_0}$ satisfies $A^{(i)}_\mu A^{(j)}_\nu = 0$ (hence $[A^{(i)}_\mu, A^{(j)}_\nu] = 0$), and $\mathcal{I}_{k_0}$ is a vector bundle over $\Gr(k_0, d)$ of fiber dimension $9m\, k_0(d - k_0) = 9m\lfloor d^2/4\rfloor$. Since $\dim \Gr(k_0, d) = \lfloor d^2/4\rfloor$, $\mathcal{I}_{k_0}$ is smooth, irreducible, and proper over $(\fraksl_d^9)^m$, so its image $\mathcal{S}_{k_0} \subset \calC_{B_m}(d)$ is closed and irreducible. For $9m \ge 9$ generic maps $k^d/W \to W$, $\sum \im(A^{(i)}_\mu) = W$ and $\bigcap \ker(A^{(i)}_\mu) = W$ recover $W$ uniquely, so $\mathcal{I}_{k_0} \to \mathcal{S}_{k_0}$ is birational of dimension $(9m + 1)\lfloor d^2/4\rfloor$ (with a second non-conjugate family via $\Gr(k_0 + 1, 2k_0 + 1)$ for odd $d = 2k_0 + 1$).

Checking~\eqref{eq:schur-overtake} for all $d \ge 3$: at $d = 3$, $\lfloor 9/4\rfloor = 2$ gives $56 < 72 < 74$; for $d \ge 4$, $4\lfloor d^2/4\rfloor \in \{d^2 - 1, d^2\}$ gives
\[
28\Bigl\lfloor\frac{d^2}{4}\Bigr\rfloor \;\le\; 7 d^2 \;<\; 9(d^2 - 1) \;<\; \frac{37}{4}(d^2 - 1) \;\le\; 37\Bigl\lfloor\frac{d^2}{4}\Bigr\rfloor.
\]
Comparing against the Cartan family $D_{\mathrm{Cartan}}(d, m) = (d-1)(9m + d)$: at $d = 3, m = 4$, $78 > 74 > 72$; at $d = 4, m = 1$, $40 > 39$; for $d \ge 5, m = 1$, $D_{\mathrm{Schur}}(d, 1) - D_{\mathrm{Cartan}}(d, 1) \ge (d-1)(6d-26)/4 \ge 4 > 0$; and for $d \ge 4$, the increment in $m$ is $9(\lfloor d^2/4\rfloor - (d-1)) \ge 9 > 0$. Thus $D_{\mathrm{Schur}}(d, m) > D_{\mathrm{Cartan}}(d, m)$ for all $d \ge 4, m \ge 1$, and collective onset begins at $m \le 4$ for every $d \ge 3$.
\end{proof}

\begin{remark}[Asymmetric Levi-Center Family]
For $m = 2$ ($d \ge 3$) and $m = 3$ ($d \ge 5$), placing $A^{(1)}$ in the centralizer $\frakgl_{d-1} \subset \fraksl_d$ (dim $(d-1)^2$) of $Z_L = \operatorname{diag}(d-1, -1, \dots, -1)$ and $A^{(2)}, \dots, A^{(m)}$ in $k Z_L$, sweeping over $\GL_d / \Stab(k Z_L)$ (dim $2(d-1)$), yields an irreducible family of dimension $D_{\mathrm{Levi}}(d, m) = 9(d - 1)^2 + 9(m - 1) + 2(d - 1)$. This beats $D_{\mathrm{Schur}}(d, m)$ at $m = 2$ ($d \ge 3$) and $m = 3$ ($d \ge 5$) while remaining strictly below $9(d^2 - 1)$ at $m = 3$ for all $d \ge 3$ ($9(d^2-1) - D_{\mathrm{Levi}}(d, 3) = 16 d - 34 > 0$).
\end{remark}

\begin{openproblem}[Moving-Subspace Bound on $B_3$ for $d \ge 3$]\label{prob:moving-m3}
For $d \ge 3$, determine whether $\dim \calC_{B_3}(d) = 9(d^2 - 1)$ globally. Because each qubit-flanking page of $B_3$ has $9$ slices in $\fraksl_d$, its slice span $U_i = \operatorname{span}(A^{(i)}_1, \dots, A^{(i)}_9)$ necessarily satisfies $0 \le u_i := \dim U_i \le 9$. Stratifying $\calC_{B_3}(d)$ into locally closed loci $\mathcal{L}_{u_1,u_2,u_3}$ where $\dim U_i = u_i$ ($0 \le u_i \le 9$, at least two $u_i > 0$, and $u_1 + u_2 + u_3 \le F_3(d) = d^2 - 1$), the fibers of $\mathcal{L}_{u_1,u_2,u_3} \to \mathcal{F}_{u_1,u_2,u_3} := \{(U_1, U_2, U_3) \in \prod_{i=1}^3 \Gr(u_i, \fraksl_d) : [U_i, U_j] = 0\}$ are open subsets of $\prod_i U_i^9$ of dimension $9(u_1 + u_2 + u_3)$. Thus $\dim \calC_{B_3}(d) = 9(d^2 - 1)$ is equivalent to
\[
\dim \mathcal{F}_{u_1, u_2, u_3} \;\le\; 9\bigl(d^2 - 1 - u_1 - u_2 - u_3\bigr) \qquad (\forall\, 0 \le u_i \le 9,\; \text{at least two } u_i > 0).
\]
(Note why both restrictions are sharp: at $d = 2$, $(u_1, u_2, u_3) = (1, 1, 1)$ gives $\dim \PP(\fraksl_2) = 2 > 0$, producing the $29 > 27$ collective dominance already at $m = 3$; and without $u_i \le 9$, taking $d = 7$, $Z = \operatorname{diag}(6,-1,\dots,-1)$, $U_2 = U_3 = k Z$, and $U_1 \in \Gr(20, \mathfrak{z}_{\fraksl_7}(Z))$ would yield $\dim \Gr(20, 36) = 320 > 9(48 - 22) = 234$.) A positive answer would also rule out collective dominance at $m = 2$ (by embedding $\calC_{B_2}(d) \hookrightarrow \calC_{B_3}(d)$ at $A^{(3)} = 0$) and pin collective onset to $m = 4$; a negative answer would establish onset at $m \le 3$.
\end{openproblem}

\section{Global Qubit Radicality and \texorpdfstring{$K_4$}{K4} 11-Component Stratification (Theorem~E)}
\label{sec:k4}

In direct contrast to the high-bond non-reducedness of Corollary~\ref{cor:non-reduced}, the qubit regime ($d_e = 2$, $\mathrm{char}\,k \neq 2$) is systematically reduced for \emph{every} finite simple graph $G$. In coordinates on $\fraksl_2 \cong k^3$, the cross-triangle commutator ideal $J_{\mathrm{comm}}$ is generated by $2\times 2$ coordinate-exchange binomials akin to binomial edge ideals and conditional-independence ideals in algebraic statistics~\cite{HHHKR10,ST13,RA11,Rau13,SZ23,CDNW25}. On $K_4$ ($4$ vertices, $6$ edges $e_0, \dots, e_5$, and $4$ triangles $\tau_0, \tau_1, \tau_2, \tau_3$), this upgrades the component classification to the exact scheme $\calC_{K_4}(2) \subset \AAsp^{108}_k$.

\begin{theorem}[Shared-Qubit Radicality and Exact 11-Component Stratification of $\calC_{K_4}(2)$]\label{thm:k4}
Let $k$ be any field with $\mathrm{char}\,k \neq 2$.
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item \emph{(Shared-qubit radicality for arbitrary private-edge bond dimensions.)} Let $G = (T, E)$ be any nonempty finite simple graph with bond dimensions $d_e \ge 2$ such that every edge $e$ belonging to two or more distinct triangles has $d_e = 2$ (while non-shared edges may have arbitrary bond dimensions $d_e \ge 2$). Then the cross-triangle commutator ideal $J_{\mathrm{comm}} \subset k[W_\triangle]$ is \emph{radical} (an explicit intersection $J_{\mathrm{comm}} = \bigcap_{I \subseteq \triangle(G)} P_I$ of prime ideals indexed by triangle support sets $I$), so the affine $k$-scheme $\calC_G$ is reduced. Consequently, whenever $p \nmid d_e$ for all $e \in E$, both $\widehat{\calO}_{\calV_G, P_G}$ and the local ring $\calO_{\calV_G, P_G}$ are \emph{reduced}.
\item \emph{(Complete graph $K_4$ with $d_e = 2$.)} For $G = K_4$ with $d_e = 2$ on all edges, the reduced $k$-scheme $\calC_{K_4}(2) \subset \AAsp^{108}_k$ has exactly $11$ minimal primes (geometrically irreducible components defined over $k$):
\begin{enumerate}\renewcommand{\labelenumii}{(\roman{enumii})}
\item \emph{Four $1$-triangle components} ($\dim 27$ each): $A_{\tau} \in \fraksl_2^{\otimes 3}$ arbitrary for one $\tau$, $A_{\tau'} = 0$ for $\tau' \neq \tau$;
\item \emph{Six $2$-triangle components} ($\dim 20$ each): for each pair $\{\tau_a, \tau_b\}$ sharing edge $e_{ab}$, the closure $Z_{ab}$ of points with $A_{\tau_a} = X_{e_{ab}} \otimes U_a$, $A_{\tau_b} = X_{e_{ab}} \otimes U_b$ ($X_{e_{ab}} \in \fraksl_2$, $U_a, U_b \in \fraksl_2^{\otimes 2}$), and $A_{\tau'} = 0$ for $\tau' \notin \{\tau_a, \tau_b\}$;
\item \emph{One $4$-triangle collective component} $Z_4$ ($\dim 16$): the image (already Zariski-closed) of the $k$-morphism
\[
\Phi_4 : (\fraksl_2)^6 \times \AAsp^4_k \longrightarrow \AAsp^{108}_k, \qquad
\bigl((X_e)_{e \in E(K_4)},\, (c_\tau)_{\tau \in \triangle(K_4)}\bigr) \;\longmapsto\; \Bigl(c_\tau \bigotimes_{e \in \tau} X_e\Bigr)_{\tau \in \triangle(K_4)}.
\]
\end{enumerate}
In particular, the four $15$-dimensional locally closed $3$-triangle active loci (where $A_{\tau_0} = 0$ and the other three $A_\tau$ are nonzero) correspond to redundant primes $P_I \supset P_{\triangle(K_4)}$: the Zariski closure of each equals the irreducible codimension-$1$ boundary Weil divisor $Z_4 \cap \{A_{\tau_0} = 0\} = \Phi_4(\{c_{\tau_0} = 0\})$ inside $Z_4$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} Fix an orthogonal basis $\{1, 2, 3\}$ of $\fraksl_2(k) \cong k^3$ ($\mathrm{char}\,k \neq 2$) on every edge shared by two or more triangles so that $[u, v] = 0 \iff u_a v_b - u_b v_a = 0$ for all $1 \le a < b \le 3$, and fix any basis $B_e := \{1, \dots, d_e^2 - 1\}$ of $\fraksl_{d_e}(k)$ on every non-shared edge $e$. Write the coordinates of $A_\tau \in \bigotimes_{e \in \tau} \fraksl_{d_e}(k)$ as variables $x_{\tau;\, \mathbf{i}}$ ($\mathbf{i} \in \prod_{e \in \tau} B_e$) in $S := k[x_{\tau;\,\mathbf{i}}]$. Since every cross-triangle commutator acts exclusively on a shared edge $e \in \tau \cap \sigma$ (where $d_e = 2$ and $B_e = \{1, 2, 3\}$), $J_{\mathrm{comm}} \subset S$ is generated by the quadratic binomials
\[
x_{\tau;\, a, \mathbf{u}}\, x_{\sigma;\, b, \mathbf{v}} \;-\; x_{\tau;\, b, \mathbf{u}}\, x_{\sigma;\, a, \mathbf{v}}
\qquad (\tau \neq \sigma,\; e \in \tau \cap \sigma,\; a, b \in \{1,2,3\}),
\]
which swap the $e$-coordinate between one variable of $\tau$ and one variable of $\sigma$ while leaving all other coordinates (including all private-edge labels) fixed. Notice that $J_{\mathrm{comm}}$ is $\Z_{\ge 0}^{\triangle(G)}$-multihomogeneous (assigning degree $\mathbf{e}_\tau$ to every $x_{\tau;\,\mathbf{i}}$).

For each subset $I \subseteq \triangle(G)$, let $E_{\mathrm{sh}}(I) := \{e \in E : |\{\tau \in I : e \in \tau\}| \ge 2\}$ be the edges shared by at least two triangles of $I$ (every such edge has $d_e = 2$), and let $E_{\mathrm{pr}}(\tau, I) := \tau \setminus E_{\mathrm{sh}}(I)$ be the private edges of $\tau \in I$. Define a $k$-algebra homomorphism $\psi_I : S \to k[y_{e,a},\, z_{\tau,\mathbf{p}}]$ (with $e \in E_{\mathrm{sh}}(I), a \in \{1,2,3\}$ and $\tau \in I, \mathbf{p} \in \prod_{f \in E_{\mathrm{pr}}(\tau, I)} B_f$; when $E_{\mathrm{pr}}(\tau, I) = \emptyset$, $z_{\tau,\emptyset}$ is a single scalar variable $c_\tau$) by
\[
\psi_I(x_{\tau;\,\mathbf{i}}) \;:=\; \begin{cases}
0, & \tau \notin I,\\[2pt]
\Bigl(\prod_{e \in \tau \cap E_{\mathrm{sh}}(I)} y_{e, i_e}\Bigr)\, z_{\tau,\, \mathbf{i}|_{E_{\mathrm{pr}}(\tau, I)}}, & \tau \in I.
\end{cases}
\]
Because the target is a polynomial domain, $P_I := \ker(\psi_I)$ is a $\Z_{\ge 0}^{\triangle(G)}$-multihomogeneous prime ideal, and every binomial generator of $J_{\mathrm{comm}}$ lies in $P_I$ (either one triangle is outside $I$, or $e \in E_{\mathrm{sh}}(I)$ so swapping $a \leftrightarrow b$ in $y_{e,a} y_{e,b}$ cancels). Thus $J_{\mathrm{comm}} \subseteq \bigcap_{I \subseteq \triangle(G)} P_I$.

Conversely, let $f \in \bigcap_{I} P_I$. Decomposing $f$ into $\Z_{\ge 0}^{\triangle(G)}$-multihomogeneous components (since both $J_{\mathrm{comm}}$ and all $P_I$ are multihomogeneous), we may assume $f$ is multihomogeneous of multidegree $\mathbf{m} \in \Z_{\ge 0}^{\triangle(G)}$ with active support $I := \{\tau : m_\tau > 0\}$. On the set $\mathcal{M}_{\mathbf{m}}$ of monomials of multidegree $\mathbf{m}$, fix any shared edge $e \in E_{\mathrm{sh}}(I)$: the $\sum_{\tau \in I:\, e \in \tau} m_\tau$ occurrences of edge $e$ across the variable factors of a monomial are partitioned into at least two nonempty parts indexed by $\{\tau \in I : e \in \tau\}$, and the generators of $J_{\mathrm{comm}}$ permit swapping the $e$-coordinate between any two positions in distinct parts. Because a complete multipartite graph with $\ge 2$ nonempty parts is connected, its edge transpositions generate the full symmetric group on all occurrences of $e$ (and swaps on distinct $e \in E_{\mathrm{sh}}(I)$ act independently without disturbing any private-edge tuple $\mathbf{i}|_{E_{\mathrm{pr}}(\tau, I)}$). Consequently, two monomials $M, M' \in \mathcal{M}_{\mathbf{m}}$ satisfy $M \equiv M' \pmod{J_{\mathrm{comm}}}$ if and only if they have the same multiset of $e$-coordinates for every $e \in E_{\mathrm{sh}}(I)$ and the same multiset of private-edge tuples for every $\tau \in I$---which holds if and only if $\psi_I(M) = \psi_I(M')$. Grouping $f = \sum_C \sum_{M \in C} c_M M$ by $\psi_I$-equivalence classes $C$, the condition $f \in P_I = \ker(\psi_I)$ forces $\sum_{M \in C} c_M = 0$ for every class $C$; choosing one representative $M_C \in C$ gives $f = \sum_C \sum_{M \in C} c_M (M - M_C) \in J_{\mathrm{comm}}$. Thus $J_{\mathrm{comm}} = \bigcap_{I \subseteq \triangle(G)} P_I$ is radical and $\calC_G$ is reduced (cf.~\cite[Thm.~5.1]{CDNW25} for the Cartwright--Sturmfels property of ordinary generalized binomial edge ideals). Since every finitely generated algebra over an arbitrary field $k$ is excellent (Grothendieck), the local ring $\calO_{\calC_G, 0}$ is reduced and excellent for every field $k$ with $\mathrm{char}\,k \neq 2$, hence its completion $\widehat{\calO}_{\calC_G, 0}$ is reduced; whenever $p \nmid d_e$ for all $e \in E$, Theorem~\ref{thm:normal-form} gives $\widehat{\calO}_{\calV_G, P_G} \cong \widehat{\calO}_{\calC_G, 0}[[U]]$, which is reduced, forcing the subring $\calO_{\calV_G, P_G} \hookrightarrow \widehat{\calO}_{\calV_G, P_G}$ to be reduced as well.

\medskip\noindent\emph{(b)} By~(a), $\calC_{K_4}(2)$ is reduced; since every locus in~(i)--(iii) is defined over $k$ as the image closure of a geometrically irreducible affine space under a $k$-morphism, it suffices to pass to an algebraic closure $\bar{k}$ and classify $\calC_{K_4}(2)(\bar{k})$ by the support set $I(A) := \{\tau \in \triangle(K_4) : A_\tau \neq 0\}$ (recalling that in $\fraksl_2(\bar{k})$ with $\mathrm{char}\,k \neq 2$, two nonzero matrices commute if and only if they are collinear).

\emph{Case $|I(A)| \le 1$:} Yields the four $27$-dimensional linear spaces $W_\tau$. None is contained in the union of the others or in any higher-support stratum (each of which has dimension $\le 20$).

\emph{Case $|I(A)| = 2$:} Say $I(A) = \{\tau_a, \tau_b\}$ sharing edge $e = e_{ab}$. Commutation of all $e$-slices of $A_{\tau_a}, A_{\tau_b} \neq 0$ forces all $e$-slices onto a common line $\bar{k} X_e \subset \fraksl_2(\bar{k})$, so $A_{\tau_a} = X_e \otimes U_a$ and $A_{\tau_b} = X_e \otimes U_b$ with $U_a, U_b \in \fraksl_2^{\otimes 2} \cong \bar{k}^9$. Dividing out the $1$-dimensional scaling $X_e \mapsto \lambda X_e, (U_a, U_b) \mapsto \lambda^{-1}(U_a, U_b)$ gives an irreducible cone $Z_{ab}$ of dimension $2 + 9 + 9 = 20$. Since $20 > 16$ and the support pair identifies $Z_{ab}$ uniquely, these give $6$ distinct irreducible components.

\emph{Case $|I(A)| = 4$ and proper incidence closure:} Every edge $e \in E(K_4)$ is shared by two active triangles, so for every $\tau$ and every $e \in \tau$, all $e$-slices of $A_\tau$ lie on a common line $\bar{k} X_e$. A $3$-tensor whose flattenings along all three modes have rank $\le 1$ is a pure tensor $A_\tau = c_\tau \bigotimes_{e \in \tau} X_e$, so every point with $|I(A)| = 4$ lies in $\im(\Phi_4)$. To control the Zariski closure $Z_4 := \overline{\im(\Phi_4)}$ cleanly, consider the incidence variety
\[
\widetilde{Z}_4 \;:=\; \Bigl\{\bigl((L_e)_{e \in E(K_4)},\, (A_\tau)_{\tau \in \triangle(K_4)}\bigr) \in (\PP(\fraksl_2))^6 \times \AAsp^{108}_{\bar{k}} \;:\; A_\tau \in \bigotimes_{e \in \tau} L_e \;\;\forall\,\tau\Bigr\}.
\]
Then $\widetilde{Z}_4$ is a rank-$4$ vector bundle over $(\PP^2)^6$, hence smooth and irreducible of dimension $6\cdot 2 + 4 = 16$. Because $(\PP^2)^6$ is proper, the projection $\pi : \widetilde{Z}_4 \to \AAsp^{108}_{\bar{k}}$ is proper, so $\pi(\widetilde{Z}_4)$ is Zariski-closed; choosing nonzero generators $X_e \in L_e$ gives $\pi(\widetilde{Z}_4) = \Phi_4((\fraksl_2 \setminus \{0\})^6 \times \AAsp^4) = \im(\Phi_4)$, proving that $\im(\Phi_4) = Z_4$ is already closed and irreducible of dimension $16$ (with $\pi$ an isomorphism over the open locus where all four $A_\tau \neq 0$).

\emph{Case $|I(A)| = 3$ (boundary-divisor coalescence):} Suppose $I(A) = \{\tau_0, \tau_1, \tau_2\}$ and $A_{\tau_3} = 0$, forming the locally closed locus $U_3$. The three active triangles share the three edges $e_{01}, e_{02}, e_{12}$, while the three edges $e_3, e_4, e_5$ of $\tau_3$ each appear in only one active triangle ($e_3 \in \tau_0$, $e_4 \in \tau_1$, $e_5 \in \tau_2$). Commutation on $e_{01}, e_{02}, e_{12}$ forces each active $A_\tau$ to have rank-$1$ flattenings along two of its three modes, hence to be a pure tensor $A_{\tau_0} = X_{e_{01}} \otimes X_{e_{02}} \otimes Y_3$, $A_{\tau_1} = X_{e_{01}} \otimes X_{e_{12}} \otimes Y_4$, $A_{\tau_2} = X_{e_{02}} \otimes X_{e_{12}} \otimes Y_5$ for nonzero $Y_3, Y_4, Y_5 \in \fraksl_2(\bar{k})$. Thus $U_3$ has dimension $3 \cdot 2 + 3 \cdot 3 = 15$ and satisfies $U_3 \subseteq \Phi_4(\{c_3 = 0\}) \subseteq Z_4 \cap \{A_{\tau_3} = 0\}$. Conversely, any point $A \in Z_4 \cap \{A_{\tau_3} = 0\} = \pi(\widetilde{Z}_4) \cap \{A_{\tau_3} = 0\}$ lifts to $((L_e)_e, A) \in \widetilde{Z}_4$ with $A_{\tau_3} = 0$, i.e.\ $c_3 = 0$ in the rank-$4$ bundle fiber; hence $Z_4 \cap \{A_{\tau_3} = 0\} = \pi(\widetilde{Z}_4 \cap \{A_{\tau_3} = 0\}) = \Phi_4(\{c_3 = 0\}) = \overline{U_3}$ is irreducible of codimension $1$ in $Z_4$. Moreover, on the open set $\{A_{\tau_0}, A_{\tau_1}, A_{\tau_2} \neq 0\} \cap Z_4$, every edge of $K_4$ lies in at least one of $\tau_0, \tau_1, \tau_2$, so all six lines $L_e$ are uniquely determined by $A$; hence $\pi$ is an isomorphism over this open set, showing $Z_4$ is smooth at the generic point of $Z_4 \cap \{A_{\tau_3} = 0\}$ and confirming that $\overline{U_3} = Z_4 \cap \{A_{\tau_3} = 0\}$ is an irreducible boundary Weil divisor of $Z_4$.

Finally, $Z_4$ is not contained in any $1$- or $2$-triangle component (as it contains points with $|I(A)| = 4$), yielding exactly $4 + 6 + 1 = 11$ geometrically irreducible components.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_k4_and_diamond_strata.pdf}
\caption{$K_4$ stratification and higher-bond $\fraksl_d$ obstruction and centralizer strata. (a)~Dimensions of strata in $\calC_{K_4}(2)_{\mathrm{red}} \subset \AAsp^{108}_k$: $4$ single-triangle ($\dim 27$), $6$ two-triangle ($\dim 20$), and $1$ four-triangle collective component ($\dim 16$), with the closures of the four $15$-dimensional $3$-triangle loci absorbed as codimension-$1$ boundary divisors ($Z_4 \cap \{A_\tau = 0\}$) inside $Z_4$ (Theorem~\ref{thm:k4}). (b)~Diamond mixed obstruction rank $81(d^2 - 1)$ (directly verified from the raw Stage-II Schur complement at $d = 2$ yielding $243$, and for $d = 3, \dots, 6$ implied by exact $\Q$ Lie-bracket surjectivity $[\fraksl_d, \fraksl_d] = \fraksl_d$), alongside exact $\Q$ Levi $(d-1)^2$ and Schur $\lfloor d^2/4\rfloor$ centralizer dimensions in $\fraksl_d$.}
\label{fig:k4}
\end{figure}

\section{Computational Corroboration, Lean 4 Formalization, and Provenance}
\label{sec:verification}

\subsection{Exact Characteristic-0 Finite-Instance Examples}

To test our theorems on concrete finite graphs without floating-point error, the repository provides a pure-stdlib Python verifier \texttt{scripts/verify.py} (writing a deterministic canonical JSON receipt \texttt{certs/verify\_receipt.json}, accompanied by $44$ fail-closed fault-injection controls in \texttt{scripts/test\_verify\_negative.py} testing specified data and structural failure modes---not claiming comprehensive fault detection; full engineering details appear in \texttt{VERIFICATION.md}). Every reported matrix rank is computed over exact $\Q$ (and hence $\C$) by one of two methods:
\begin{enumerate}\renewcommand{\labelenumi}{(\Alph{enumi})}
\item \emph{Two-sided characteristic-$0$ certification} (for large sparse Jacobians $J_{\mathrm{RT}}$, orbit actions $\mathcal{L}$, and Stage-II matrices): an $\F_{251}$ rank lower bound $\rank_\Q(M) \ge \rank_{\F_{251}}(M)$ paired with explicit exact integer kernel, stabilizer, or $\Q$-independent lift vectors verified over $\Z$, matching the ambient dimension and proving $\rank_\Q(M) = \rank_{\F_{251}}(M)$.
\item \emph{Direct exact rational elimination over $\Q$} (\texttt{fractions.Fraction}, zero modular reduction) for all flattening cut ranks, sampled $\Phi_4/\Phi_3$ Jacobian ranks, Stage-II lift coefficient independence, and $\fraksl_2$--$\fraksl_6$ Lie-bracket and centralizer matrices. Direct rational elimination detects rank-changing perturbations divisible by $251$ over $\Q$ (whereas rank-preserving perturbations are outside the scope of a rank check).
\end{enumerate}

A particularly illustrative example on the qubit diamond $K_4 - e$ (edges $e_0 = \{0,1\}$ shared, $e_1=\{0,2\}, e_2=\{1,2\}, e_3=\{0,3\}, e_4=\{1,3\}$) shows how little bipartition spectra alone distinguish within $\calV_{K_4 - e}$: setting $|x\bar{x}\rangle := |x_0 x_0, \dots, x_4 x_4\rangle$ ($x \in \{0,1\}^5$), the hypergraph cubic-phase tensors $P_{ijk} := \sum_{x} (-1)^{x_0 x_1 x_2} |x\bar{x}\rangle$ and $P_{ijk+ilm} := \sum_{x} (-1)^{x_0 x_1 x_2 + x_0 x_3 x_4} |x\bar{x}\rangle$ both lie in $\calV_{K_4 - e}$ and share the \emph{exact same} integer cut Gram characteristic polynomials $\det(\lambda I - \Flat_B(T)\Flat_B(T)^T)$ as $P_0$ across all $7$ nontrivial bipartitions, yet their $\GL_{\mathrm{loc}}$-orbit dimensions jump strictly from $142$ (stabilizer $18$) to $148$ ($12$) and $152$ ($8$). Thus, on the qubit diamond $K_4 - e$, identical bipartition entanglement spectra coexist with genuinely distinct local-$\GL$ orbits inside $\calV_{K_4 - e}$.

Table~\ref{tab:certs} summarizes the finite-instance exact $\Q$ checks, including the diamond opposing-cut batch $T(M_1, M_2) = (I + M_1 \otimes Z_1 \otimes Z_2)(I + M_2 \otimes Z_3 \otimes Z_4)P_0$ with $H = Z := \begin{psmallmatrix}1 & 0 \\ 0 & -1\end{psmallmatrix}$, $X := \begin{psmallmatrix}0 & 1 \\ 1 & 0\end{psmallmatrix}$, $E := \begin{psmallmatrix}0 & 1 \\ 0 & 0\end{psmallmatrix}$, $F := \begin{psmallmatrix}0 & 0 \\ 1 & 0\end{psmallmatrix}$ and $(M_1, M_2)$ ranging over $(H,H)$, $(H,X)$, $(H,E)$, $(E,E)$, and $(F,F)$, the raw $729$-column Stage-II bilinear Schur complement with $486$ $\Q$-independent exact $\Z$-lifts, sampled rational Jacobian checks of $d\Phi_4/d\Phi_3$ on $K_4$ (plus both nilpotent-fixture and off-grid $3$-triangle boundary samples), the $14$-monomial exact-$\Z$ non-membership certificate $L$ of Corollary~\ref{cor:non-reduced}, and all $15$ cuts of $B_3$.

\begin{table}[t]
\centering
\footnotesize
\caption{Exact characteristic-$0$ finite-instance receipts in \texttt{certs/verify\_receipt.json} (Method~A: two-sided $\F_{251}$ LB + exact $\Z$-kernel/lift UB; Method~B: direct exact $\Q$ elimination).}
\label{tab:certs}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.2cm}
  >{\raggedright\arraybackslash}p{3.3cm}
  >{\raggedright\arraybackslash}p{1.4cm}
  >{\raggedright\arraybackslash}p{5.4cm}
  >{\raggedright\arraybackslash}p{1.6cm}@{}}
\toprule
Graph / Object & Matrix / Check & Method & Certified Exact $\Q$ Result & Theorem \\
\midrule
$K_3, K_4-e$ & $\Delta \to Y$ cuts \& $2\sqrt{3}-3$ & Exact $\Z$ & Cuts equal; $(3 + \frac{46410161}{10^8})^2 < 12 < (3 + \frac{46410162}{10^8})^2$ & Thm.~\ref{thm:metric-rigidity} \\[2pt]
$C_4$ (dim $256$) & $J_{\mathrm{RT}}$ ($288\times 256$), $\mathcal{L}_{P_0}$ & (A) & $\rank_\Q(J_{\mathrm{RT}})=207$ ($49$ ker); $\rank_\Q(\mathcal{L})=49$ ($15$ stab); excess $=0$ & Thm.~\ref{thm:infinitesimal} \\[2pt]
$K_4-e$ ($1024$) & $J_{\mathrm{RT}}$ ($1152\times 1024$), $\mathcal{L}$ & (A) + $\Z$ & $\rank_\Q(J_{\mathrm{RT}})=828$ ($196$ ker); orbits $142, 148, 152$; identical $7$-cut Gram charpolys & Thms.~\ref{thm:infinitesimal}, \ref{thm:normal-form} \\[2pt]
$K_4-e$ Stage~II & $[4J_{\mathrm{RT}}\mid Q_{\mathrm{mixed}}]$; $5$-tensor batch & (A) \& (B) & Obstruction $\rank_\Q = 243$ ($486$ $\Q$-indep.\ $\Z$-lifts); batch max opposing-cut ranks $[8,16,12,8,8]$ & Thm.~\ref{thm:normal-form} \\[2pt]
$K_4$ ($4096$) & $J_{\mathrm{RT}}$, $\mathcal{L}_{P_0}$; sampled $4$-tri/$3$-tri cuts \& $d\Phi_4/d\Phi_3$ & (A) \& (B) & $\rank_\Q(J_{\mathrm{RT}})=3753$ ($343$ ker), $\rank_\Q(\mathcal{L})=235$; sampled $4$-tri \& $3$-tri cuts OK (nontrivial support); non-comm.\ $\to 32$; sampled $d\Phi$ ranks $16, 16, 15$ & Thms.~\ref{thm:infinitesimal}, \ref{thm:normal-form}, \ref{thm:k4} \\[2pt]
$B_3$ ($16384$) & All $15$ cuts (commuting); $2$ opposing cuts (non-comm.) & (B) & All $15$ cuts preserved on commuting samples; designated opposing-cut flip $(16,32)\leftrightarrow(32,16)$ & Thms.~\ref{thm:normal-form}, \ref{thm:book} \\[2pt]
$\fraksl_2$--$\fraksl_6$ & $[\fraksl_d,\fraksl_d]$, Schur, Levi centralizers & (B) & Brackets $3,8,15,24,35$; Schur $1,2,4,6,9$; Levi $1,4,9,16,25$ & Thm.~\ref{thm:book} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Standalone Lean 4 Supporting Lemmas and Explicit Chain of Trust}
\label{sec:lean}
The standalone zero-Mathlib Lean~4 package in \texttt{lean/} (Lean \texttt{v4.36.0}, zero \texttt{sorry}, zero \texttt{native\_decide}) passes build-time auditing via \texttt{AxiomAudit.lean} strictly within \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. It formalizes supporting discrete, combinatorial, and finite-algebraic lemmas across six modules:
\begin{itemize}\raggedright
\item \texttt{IntersectingFamily.lean}: finite $2$-uniform star-vs-triangle dichotomy, sector trichotomy, cut-invisibility iff star-or-triangle, triangle majority partition, diamond uniqueness, and two-cut separation.
\item \texttt{MatrixCore.lean}: integer matrix algebra (\texttt{MatZ}), oriented transpose-commutation, $\fraksl_d$ Cartan/root brackets (yielding $2 E_{ab}$ on root matrices, spanning in $\mathrm{char}\,k \neq 2$), and square-complement block Schur factorization over \texttt{MatZ}.
\item \texttt{SchurBookExtremal.lean}: the colored-digraph counting proof of Theorem~\ref{thm:book}(a) conditional on the diagonal-dimension bound $r_j \le c_{\neq j} - 1$ (\texttt{diag\_const\_on\_compExcept}, \texttt{crossCommuting\_master\_ineq}, \texttt{torus\_fixed\_extremal\_m3}, \texttt{torus\_fixed\_extremal\_m4}), Schur square-zero witnesses, and the book-graph dimension inequalities (including \texttt{schur\_overtakes\_single\_at\_m4} for $d \ge 3, m \ge 4$ and \texttt{levi\_beats\_schur\_m2} for $d \ge 3$).
\item \texttt{K4Stratification.lean}: $\fraksl_2$ collinearity, explicit containment of all four $3$-triangle loci inside $\Phi_4(\{c_\tau = 0\})$, exhaustive set-theoretic $11$-branch equivalence over $\Q$ (\texttt{k4\_commutes\_iff\_eleven\_branches}), and irredundancy witnesses for all $11$ branches.
\item \texttt{RankCertBridge.lean}: generic two-sided characteristic-$0$ rank bridge (\texttt{two\_sided\_char0\_rank\_bridge} via Steinitz exchange over $\Q$), a concrete $p = 251$ instantiation on the $3\times 9$ $\fraksl_2$ bracket matrix, and abstract opposing-lift matrix identities (plus auxiliary arithmetic checks omitted from headline provenance).
\item \texttt{CrossCommNilpotent.lean}: kernel-verified exact-$\Z$ $14$-monomial non-membership certificate $L$ for the $d = 3$ four-matrix cross-commuting ideal (strictly off-diagonal support, annihilation of all $2916$ multidegree-$(1,1,1,1)$ cross-commutator generators, and $L(([A,B][C,D])_{00}) = 1$).
\end{itemize}
Table~\ref{tab:trust} (mirrored in machine-readable form in \texttt{THEOREM\_MAP.json}) states the exact provenance boundary between Lean-verified supporting lemmas, exact $\Q$ finite-instance checks, and the analytic proofs in Sections~\ref{sec:metric-rigidity}--\ref{sec:k4}. To prevent any overstatement from module or theorem names: no determinantal Jacobian, formal-local-ring isomorphism, radicality proof, or geometric component dimension is presently verified end-to-end in Lean.

\begin{table}[t]
\centering
\footnotesize
\caption{Exact provenance boundary across Theorems~A--E and Corollaries~\ref{cor:spectral-sat}, \ref{cor:tf-scheme}, \ref{cor:smooth}, \ref{cor:non-reduced} (see also \texttt{THEOREM\_MAP.json}).}
\label{tab:trust}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.4cm}
  >{\raggedright\arraybackslash}p{3.9cm}
  >{\raggedright\arraybackslash}p{3.4cm}
  >{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
Result & Lean~4 Supporting Lemmas (\texttt{lean/}) & Exact $\Q$ Instances (\texttt{verify.py}) & Analytic Proof (Human-Auditable) \\
\midrule
Thm.~\ref{thm:metric-rigidity} \& Cor.~\ref{cor:spectral-sat} & Star/triangle dichotomy, cut invisibility & $\Delta\to Y$ cuts, $2\sqrt{3}-3$ $\Z$-bracket & Real LP duality (Lem.~\ref{lem:lc}), $1$-cut locking, fiber blocking, Strassen points \\[3pt]
Thm.~\ref{thm:infinitesimal} & Sector trichotomy, generic two-sided rank bridge & $C_4, K_4-e, K_4$ two-sided $\rank_\Q$ certs & Orbit smoothness ($p\nmid d_e$), general-$G$ tangent split \\[3pt]
Thm.~\ref{thm:normal-form} \& Cors.~\ref{cor:tf-scheme}--\ref{cor:non-reduced} & Oriented transpose, \texttt{MatZ} block Schur, diamond cuts, $d\!=\!3$ $14$-monomial $L$ & Stage~II $243$ ($486$ $\Q$-indep.\ $\Z$-lifts), $d\!=\!3$ $L$ check, $B_3$ $15$-cut & Formal IFT, edge-by-edge $m_e - m_e^{\mathrm{op}}$ factorization over $R$, Nakayama, $3\times 3$ Jordan vanishing, $d>3$ idempotent separation \\[3pt]
Thm.~\ref{thm:book} & Colored-digraph master ineq.\ \& $F_3/F_4$ (given $r_j \le c_{\neq j}-1$), $B_m$ dims & $\fraksl_2$--$\fraksl_6$ brackets, Schur/Levi centralizers & Torus limit $(U_i)\!\to\!(D_i,E_i)$, Grassmannian birationality (Open Prob.~\ref{prob:moving-m3}) \\[3pt]
Thm.~\ref{thm:k4} & Exhaustive irredundant $11$-branch $\Q$-equiv.\ \& $c_\tau=0$ match & Sampled $d\Phi_4/d\Phi_3$ exact $\Q$ ranks $16, 16, 15$ & Exchange-ideal radicality $J_{\mathrm{comm}}=\bigcap_I P_I$ (part~a), proper incidence $\widetilde{Z}_4$, Zariski irreducibility over $\bar{k}$ \& Weil boundary divisors \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Authorship, AI Assistance, and Acknowledgments}
This work is AI-assisted research conducted under human direction, with substantial AI assistance in literature synthesis, proof exploration, verification software engineering, drafting, and Lean~4 formalization, supplemented by automated independent multi-model adversarial review and machine verification. We gratefully acknowledge automated independent AI refereeing for surfacing the $d = 3$ $14$-monomial nilpotent witness that enabled the complete reducedness classification in Corollary~\ref{cor:non-reduced}. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors. The exact provenance of every result is recorded in Table~\ref{tab:trust} and \texttt{THEOREM\_MAP.json}: the infinite-family, multicommodity-flow, formal-scheme, smoothness, radicality, non-reducedness, and algebro-geometric proofs in Sections~\ref{sec:metric-rigidity}--\ref{sec:k4} rest on the analytic arguments presented here, corroborated by exact $\Q$ finite-instance checks in \texttt{scripts/verify.py} and supporting zero-\texttt{sorry} Lean~4 lemmas in \texttt{lean/}.

\end{document}